\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
  a4paper,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=28mm]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\def\maxwidth{\ifdim\Gin@nat@width>\linewidth\linewidth\else\Gin@nat@width\fi}
\def\maxheight{\ifdim\Gin@nat@height>\textheight\textheight\else\Gin@nat@height\fi}
\makeatother
\setkeys{Gin}{width=\maxwidth,height=\maxheight,keepaspectratio}
\makeatletter
\def\fps@figure{htbp}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdfcreator={LaTeX via pandoc}}

\author{}
\date{}

\hypersetup{pdftitle={Identifying Relative Entropy from Constrained Choice},pdfauthor={Etsuo Kato},pdfsubject={Constrained choice and information projection (MSC 94A17, 39B82, 90C25, 90C40)},pdfkeywords={information projection, convex divergence, inverse optimization, functional equations, regular variation, inverse reinforcement learning}}
\begin{document}

\section{Identifying Relative Entropy from Constrained
Choice}\label{identifying-relative-entropy-from-constrained-choice}

\textbf{Etsuo Kato}\\
\href{https://orcid.org/0009-0009-4172-0817}{ORCID
0009-0009-4172-0817}\\
2 January 2027

\subsection{Abstract}\label{abstract}

A researcher observes the distribution chosen from a fixed line segment
of probability laws. The reference distribution varies. When do those
observations identify the cost as relative entropy? We give a selective
survey of the three-site experiment, with proofs organized around the
range of the likelihood ratios. One interior mean suffices for exact
identification among finite convex generators if the reward is known to
vanish. An unknown reward introduces a total variation ambiguity whose
survival depends on both the geometry and the direction of testing. A
single tilt applied at every reference contains more information than
its integer multiples applied only at feasible laws. For approximate
observations we compare three forms of error by deriving a uniform
inverse estimate, a sharp objective-gap threshold and a characterization
of vanishing oscillation on distant tilt intervals. We give finite
interpolation and uncertainty calculations and distinguish cost
calibration from reward recovery under feedback. The comparisons focus
on what is held fixed in each identification theorem.

\textbf{Keywords} · information projection, convex divergence, inverse
optimization, functional equations, regular variation, inverse
reinforcement learning.

\textbf{MSC 2020} · 94A17, 39B82, 90C25, 90C40.

\subsection{1. A fixed constraint as an identification
experiment}\label{a-fixed-constraint-as-an-identification-experiment}

Suppose an instrument reports the fraction assigned to the middle of
three actions. The mean of the chosen action is set in advance. The
instrument can be run again with a different reference distribution but
the same feasible choices. At first sight such a record seems poorly
suited to learning a function of a positive real variable. Each
observation supplies at most one scalar condition. The crucial resource
is the ability to change the three arguments of the unknown function
while keeping a linear relation among them.

For example, take the actions \(-1,0,1\) and prescribe mean zero. With
reference probabilities \((p_-,p_0,p_+)\) the relative entropy
prediction for the middle mass is

\[
\frac{p_0}{p_0+2\sqrt{p_-p_+}}.
\]

If this prediction is exact for every positive reference, what else
could have generated it? There are three quite different answers. With
no reward, only a nonnegative multiple of KL survives in the class
considered here. A freely chosen but fixed vector of rewards allows an
additional cost proportional to total variation. With a reward contrast
that can be changed separately at each reference, any differentiable
strictly convex cost can be fitted by setting that contrast equal to its
derivative along the feasible line at the observation. Distinguishing
these three answers is central to using the theory.

\subsubsection{1.1 Reading guide and
scope}\label{reading-guide-and-scope}

We synthesize six December 2026 preprints by the author {[}14,16--20{]}.
The numbering follows the broader overview \cite{S}. The theoretical
results attributed to these papers are prior results. Proofs are
included to make the assumptions and their interactions checkable.
Several arguments translate the originals into common notation or
establish only the part used here. No priority claim is made for the
interpolation calculations or examples.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.33}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.29}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.38}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Observation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Additional restriction
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Conclusion
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
KL fit at a dense set of suitable priors & Zero reward & Global form of
the generator, §4 \\
Rewarded KL fit & Common unknown reward & Complete upward-test
alternatives, §5 \\
Anchored lattice tests & Zero reward & Arithmetic and interval coverage,
§6 \\
One global tilt step & Feasible inputs fixed, interior fits & Global KL
form, §7 \\
Uniform error in fitted log odds & Bounded log-scale curvature &
Derivative and contrast bounds, §8 \\
Small objective loss on upward tests & Upper curvature bound & A
threshold for finite approximation, §9 \\
Distant local oscillation on the negative half-orbit & Two-sided
curvature bounds & A half-line and a tail condition, §10 \\
Finite interior choices & Global secant restrictions & Identified
intervals, §11 \\
Multiple controlled environments & Calibrated KL cost & A projected
linear system, §12 \\
\end{longtable}

The first seven rows concern many distinct inputs even when the step,
the statistic or the mean is unique. In particular the single-step
theorem is an assertion about a function on an open simplex. It gives no
guarantee that one pair of optimizer evaluations can certify a
divergence.

\subsubsection{1.2 What counts as
identification?}\label{what-counts-as-identification}

Throughout, an observation need only belong to the argmin. A model
\emph{rationalizes} a collection if a single admissible objective
specification makes all the recorded choices optimal. A tie at one input
is permitted. Identification of an objective up to scale, identification
of its numerical scale, and uniqueness of its optimizer are separate
conclusions. Whenever a claim concerns an observed selector at inputs
outside the tested set, we explicitly use uniqueness or a separate
invariance hypothesis.

We work with population choices. Section 11 distinguishes deterministic
error in estimated probabilities from error in a first-order condition.
Statistical consistency of a sampling procedure requires further
assumptions. The survey does not treat asymptotic normality, convergence
of a learning algorithm, or identification from a single realized
trajectory.

\subsection{2. Neighboring characterizations and the extent of
overlap}\label{neighboring-characterizations-and-the-extent-of-overlap}

\subsubsection{2.1 Projection geometry and axioms for
inference}\label{projection-geometry-and-axioms-for-inference}

Kullback and Leibler \cite{KL} studied information in statistical
discrimination and sufficiency. In the convex family of information
measures associated with Csiszár \cite{C67}, the orientation of the
likelihood ratio matters. Our convention puts the law being chosen in
the numerator, and the reference supplies the weights. The
finite-dimensional projection argument of §3 belongs to the classical
geometry of information projections \cite{C75}. Its inverse is a separate
question. The Pythagorean identity gives equality of certain
\emph{values} for KL. In the inverse problem the observer sees only the
location of a minimum, with no value observations.

Shore and Johnson \cite{SJ,JS} analyze consistency requirements including
independence of systems and treatment of subsets. Johnson and Shore
\cite[p.~942]{JS} explain why the original discrete axioms alone do not
force the use of the prior. A rule that always maximizes entropy can
ignore it. Their correction distinguishes two statements. Property 2
preserves a prior whenever it already satisfies the information. The
added Axiom V imposes the weaker identity for the null constraint, under
which every law is admissible. With the other axioms this repairs the
discrete argument. Theorem 7.1 uses the feasible-prior property on one
particular slice, \(R(q(t))=q(t)\). It never observes the
null-constraint experiment. In our setting Jensen guarantees that a
feasible prior minimizes the divergence, but with ties it need not be
the law selected.

Csiszár \cite{Cs,C08} studies selection rules on families of linear
inverse problems. Locality, regularity and consistency under combining
systems restrict the rule, with the choice of consistency requirement
central to the distinction between least squares and entropy. A uniform
unconstrained distribution is part of the classical maximum-entropy
formulation. A family of selections for different constraint sets
permits comparisons under restriction of those sets. Our data never
require an answer on a second mean slice. In exchange we impose the
separable perspective form of the objective at the outset.

The exact content of independence matters here. Uffink \cite{Uf} examines
the consistency arguments for unique maximum-entropy inference. Jizba
and Korbel \cite{JK19} argue that their reading of the Shore--Johnson
conditions admits a wider, one-parameter class. Their later analysis
\cite{JK26} distinguishes agreement with the separately fitted marginals
from a requirement that the joint fit be their product. To see the
logical distinction, start with two fair binary marginals. The joint law

\[
\begin{pmatrix}
1/4+\epsilon&1/4-\epsilon\\
1/4-\epsilon&1/4+\epsilon
\end{pmatrix},\qquad |\epsilon|<1/4,
\]

has those marginals for every such \(\epsilon\), but only \(\epsilon=0\)
gives the product. This illustrates the distinction between the
requirements without deciding which interpretation of the axioms is
appropriate. None of the proofs below imposes independence of systems.
There is a direct link to the corrected discrete argument. Under
uniqueness, subset independence, invariance and Axiom V, \cite[Theorem IIa]{JS} obtains an equivalent criterion of the form
\(\sum_i q_i h(q_i/p_i)\). Setting \(f(u)=u h(u)\) gives the perspective
form on positive laws. This step precedes the use of system
independence. We assume the form directly, with a common convex scalar
function in \(\sum_i p_i f(q_i/p_i)\).

One can see the cost of this restriction directly. On a fixed slice any
function of the attained mean and the reference may be added to the
objective without changing a single comparison. Even adding the square
of the mean error times an arbitrary nonnegative function of the
candidate is invisible. These changes generally destroy the common
scalar-generator representation. A conclusion about all objectives on a
simplex would therefore be false.

Trésor, van de Laar and de Vries \cite{TVV} study how an inference
procedure responds to reformulations of information. Their hierarchy
passes from \(f\)-divergences to \(\alpha\)-divergences and then to KL.
At the last step the invariance under positive reweighting in Axiom I5
is imposed together with the other hypotheses of \cite[Theorem 4.9(iii)]{TVV}, including continuity and coherence with finite
discretizations. Moreover, the weight transformation can also affect
which prior represents an inference rule \cite[§1]{17}. A likelihood tilt
in §7 changes the input to the very same constrained problem. The
distinction persists even when two conventions give the same formula.
Integrating \(-\log(p_i/q_i)\) against \(q_i\) gives the KL cost used
here, whereas integrating \(-\log(q_i/p_i)\) against \(p_i\) reverses
it. The detailed comparison with weighted information sets in \cite[§4.6]{17} concerns additional structure of the inference operator.

\subsubsection{2.2 Nearby inverse problems and value
characterizations}\label{nearby-inverse-problems-and-value-characterizations}

The reconstruction problem of Bec, Le Corre and Garivier \cite{BLG} also
starts from moment information. It compares moment matching with best
approximation in a family associated with the generator. In the
formulation discussed in \cite[§1]{14}, a law \(\mu\) with specified
moments is approximated by varying the \textbf{second} argument
\(\nu_\theta\) of \(D_f(\mu\Vert\nu_\theta)\). The family itself depends
on \(f\). Under the strict convexity and \(C^2\) assumptions in \cite[Theorem 10]{BLG}, the entropy-adapted property singles out KL up to
positive scale at the divergence level. In the formulation of \cite[§1]{14}, one fixes an admissible family of statistics including a constant
and a nonconstant statistic. Across finite spaces and full-support
references, whenever the associated family contains a moment match, it
must be a best approximation for every law with those moments. The
existence qualification matters when the range of possible moments is
restricted. In the fixed-slice experiment the candidate ranges over the
same line for every proposed generator and the benchmark is calculated
by ordinary exponential tilting.

The difference shows up before any characterization theorem is invoked.
For smooth \(f\) and positive coordinates, writing \(z_i=q_i/p_i\), the
two unconstrained partial derivatives are

\[
\partial_{q_i}D_f=f'(z_i),\qquad
\partial_{p_i}D_f=f(z_i)-z_i f'(z_i).
\]

For KL these are \(1+\log z_i\) and \(-z_i\). Changing which variable is
optimized changes the score. A theorem about best approximation in a
smooth model family does not immediately supply the nonsmooth
classification on a fixed line.

Vecer \cite{V} considers equivariance of a projected martingale measure
under a change of numeraire. In the elementary likelihood-ratio
comparison, the normalization conditions are \(E_P Z=E_P(LZ)=1\) and the
transformed criterion involves \(E_P f(LZ)\). For \(f(u)=-\log u\) the
change adds a constant. Conversely, the uniform test in \cite[Theorem 6]{V} requires \(Z=1\) to minimize \(E_P f(LZ)\) under both constraints
for every finite positive \(P\) and positive \(L\) with \(E_P L=1\). For
convex \(C^1\) generators this forces \(f(u)=-c\log u+A(u-1)\) after
normalization, with \(c\ge0\). In our convention this generator gives
\(cD_{\rm KL}(p\Vert q)\). To see why orientation cannot be ignored,
take \(p=(1/2,1/3,1/6)\) and the centered symmetric slice
\((w,1-2w,w)\). Reverse KL maximizes \((p_-+p_+)\log w+p_0\log(1-2w)\),
giving \(w=1/3\). Ordinary KL gives
\(w=\sqrt{1/12}/(1/3+2\sqrt{1/12})\), strictly smaller. The two
conclusions are compatible because the transformations and the variable
laws differ.

Jiao et al.~\cite{J} prove that the intersection of the Bregman and
\(f\)-divergence classes selects KL even on a binary alphabet. Their
binary exceptions for other properties should be distinguished from this
intersection theorem. A Bregman representation imposes identities across
pairs of arguments. Here the failure on two points comes simply from
solving two independent affine equations for two unknowns. No pair of
distinct feasible laws remains for comparison.

A different line of work characterizes the numerical value of relative
entropy. Leinster \cite{Le} uses a chain rule, while Baez and Fritz
\cite{BF} work with composition of measurements and probabilistic
hypotheses on finite spaces. Numerical identities constrain the scale of
changes under composition. In a choice experiment an increasing
transformation of the whole criterion preserves every argmin, even
though it may violate such identities or leave the prescribed generator
class.

\subsubsection{2.3 Updating, attention and random
choice}\label{updating-attention-and-random-choice}

Bissiri and Walker \cite{BW} consider converting information expressed as
loss into a probability update. For KL, two successive unconstrained
updates by losses \(l_1,l_2\) multiply weights by \(\exp(-l_1-l_2)\)
after normalization. That calculation helps explain why a known linear
reward can be absorbed into the reference. Sequential coherence makes
comparisons across updates. The proof of §5 only uses static comparisons
at different references, and absorbing a reward into the
\emph{candidate} divergence before establishing its form would be
circular.

\textbf{Inertial updating.} Dominiak, Kovach and Tserenjigmid \cite{DKT}
infer a posterior from conditional preferences when information is
represented by a set \(I\) of probability laws. Their updating rule
selects a law in \(I\) minimizing a subjective distance from the prior.
For a positive prior \(p\) and posterior \(q\), their Bayesian
divergence \cite[Definition 5]{DKT} has the form

\[
d_p(q)=-\sum_i p_i\,\sigma(q_i/p_i),
\]

where \(\sigma\) is differentiable and strictly concave. Taking
\(f(u)=\sigma(1)-\sigma(u)\) yields \(D_f(q\Vert p)=d_p(q)+\sigma(1)\).
The normalization changes no choice. The case \(\sigma(u)=\log u\) gives
\(D_{\rm KL}(p\Vert q)\), the reverse orientation in this survey.

Why can a rich set of observations still fail to identify the generator?
Consider the event constraint \(q(E)=\beta\), with \(0<p(E),\beta<1\).
Jensen applied separately to \(E\) and its complement gives

\[
D_f(q\Vert p)\ge p(E) f\!\left(\frac{\beta}{p(E)}\right)
+(1-p(E))f\!\left(\frac{1-\beta}{1-p(E)}\right).
\]

Equality for strictly convex \(f\) requires constant ratios within each
cell. Consequently every such generator preserves the two conditional
laws and gives the same update \cite[Proposition 1]{DKT}. A three-state
experiment with an indicator statistic still has this problem. With
three distinct statistic values, the ratios in (2) can instead be
distinct, and the weighted score equation becomes informative.

For at least four states, \cite[Proposition 6]{DKT} characterizes the
logarithmic case within Bayesian divergences on the interior by scale
invariance together with independence of irrelevant events, or
equivalently by a strengthened independence condition, across priors.
Immediately after Proposition 6 the authors specify that Strong
Independence of Irrelevant Events alone gives the characterization
already for three states, the size used here.

Their Proposition 8 gives a different comparison. For at least four
states, or three with a nonuniform prior, a pair of twice-differentiably
generated Bayesian distances inequivalent under positive affine
transformations can be distinguished by some information set. That set
may depend on the pair. Theorem 4.1 here fixes one mean slice in advance
and uses different priors to exclude every generator outside the family
\(cu\log u+A(u-1)\) with \(c\ge0\).

\clearpage\textbf{Why vary the prior?} Fix \(p=(1/3,1/3,1/3)\) and consider the
strictly convex generators \(f_1(u)=(u-1)^2/2\) and
\(f_2(u)=(u-1)^4/4\). Write \(e_i=q_i/p_i-1\). Since \(\sum_i e_i=0\),
squaring \(\sum_{i<j}e_ie_j=-\sum_i e_i^2/2\) gives
\(\sum_{i<j}e_i^2e_j^2=(\sum_i e_i^2)^2/4\). The cross terms vanish
because they sum to \(2e_1e_2e_3\sum_i e_i\). Hence

\[
\sum_i e_i^4=\tfrac12\Big(\sum_i e_i^2\Big)^2,
\qquad D_{f_2}(q\Vert p)=\tfrac32 D_{f_1}(q\Vert p)^2.
\]

The two divergences rank every pair of candidates alike at this prior.
Even observing all feasible sets cannot separate them.

Now keep the centered slice \((w,1-2w,w)\) from §2.2 and switch to
\(p=(1/2,1/3,1/6)\). Here \(w\) is the mass at each outer site, so the
total outer mass of §3 is \(t=2w\). At \(w=3/10\) the residuals are
\((-2/5,1/5,4/5)\). The derivative with respect to \(w\) is
\(e_1-2e_2+e_3=0\) for \(f_1\) and \(e_1^3-2e_2^3+e_3^3=54/125>0\) for
\(f_2\). Strict convexity makes this point the unique quadratic
minimizer, while a small decrease in \(w\) improves the quartic
objective. One change of prior separates this pair. Theorem 4.1
addresses the stronger task of testing the KL benchmark against an
entire class.

Zhao \cite[Theorem 2]{Zh} studies reports comparing the probabilities of
events, such as \(q(A_1)\ge q(A_2)\). Adding conservatism to
exchangeability, stationarity and reduction gives a KL minimization
rule. The objective integrates \(-\log(dq/dp)\) against the prior \(p\)
and thus has the same orientation as the logarithmic case of \cite{DKT}.
The two results use different behavioral primitives and restrictions on
information. Neither treats an observed optimizer on one fixed
three-site mean slice as the sole datum at each prior.

\textbf{Preference and implementation costs.} Two decision-theoretic
comparisons clarify what it means to observe a cost. Strzalecki \cite{St}
axiomatizes multiplier preferences in robust decision making. In a
finite formulation, a payoff vector \(X\) is evaluated by minimizing
\(q\cdot X+\tau D_{\rm KL}(q\Vert p)\) over alternative beliefs, with
\(\tau>0\). Without a mean constraint the value is
\(-\tau\log\sum_i p_i e^{-X_i/\tau}\), as follows by subtracting the
divergence to the normalized tilted law. Preference data compare these
values across acts. In our setting the minimizing law itself is
recorded, and the constraint can prevent the unconstrained tilt from
being feasible.

Mattsson and Weibull \cite{MW} model the effort of implementing a choice
relative to a default distribution. The working paper \cite[§2.1, Proposition 1]{MW00} gives an explicit characterization attributed to Hobson
\cite{Hob}. Within its class of continuous costs vanishing exactly at the
default, simultaneous relabeling symmetry, monotonicity for uniform
choices on subsets of a uniform default, and decomposition under binary
partitions characterize \(cD_{\rm KL}(q\Vert p)\) with \(c>0\) in our
notation. For instance the cost of choosing uniformly on \(k\) of \(n\)
equiprobable alternatives is \(c\log(n/k)\). For a binary partition
\(\mathcal B\), the decomposition reads, for positive laws,

\[
C(q,p)=C(q_{\mathcal B},p_{\mathcal B})
+\sum_{B\in\mathcal B}q(B)C(q(\cdot\mid B),p(\cdot\mid B)),
\]

where the subscript denotes the two block masses. Splitting the log
ratio into block and conditional terms verifies this identity for KL.
The weights are the chosen probabilities, which explains the
orientation. This approach imposes comparisons of cost values across
outcome sets. Our experiment assumes a scalar generator and obtains the
same orientation by comparing minimizers at one fixed alphabet size. It
requires no decomposition axiom.

In rational inattention, Caplin and Dean \cite{CD} develop
revealed-preference tests for costly information acquisition. Caplin,
Dean and Leahy \cite{CDL} use invariance under compression to
characterize Shannon-based behavior and consider generalizations.
Bloedel, Denti and Pomatto \cite{BDP} study costs on experiments through
multivariate divergences. A useful point of contact is the expression
for mutual information when a state has law \(\pi\) and state-dependent
action probabilities are \(q^s\),

\[
I(S;A)=\sum_s\pi_s D_{\rm KL}(q^s\Vert\bar q),
\qquad \bar q=\sum_s\pi_s q^s .
\]

Here \(\bar q\) depends on the entire decision rule. Treating it as an
independently assigned prior in each row changes the experiment. With a
prescribed reference \(p\) the same sum of row costs instead equals
\(I(S;A)+D_{\rm KL}(\bar q\Vert p)\) by splitting the logarithm. That
extra term alters incentives whenever the marginal action law can
change. A rowwise comparison is valid only with explicit control of the
reference and of any coupling constraints.

Perturbed utility models \cite{FIS,LYL} put convex penalties directly on
choice probabilities. Their observable variation can include changes in
deterministic utility. In the experiment here the perturbation changes
with \(p\) according to one prescribed perspective formula. The finite
inequalities of §11 exploit repetitions of a \emph{ratio} even when
reward vectors or references themselves never repeat.

The table compares the reformulation, projection and choice problems in
§§2.1--2.3. Where a law is selected, \(q\) denotes that law and \(p\)
the reference. Thus in \cite{BLG} we write \(p=\mu\) and
\(q=\nu_\theta\). The fitted law occupies the second slot. Each row uses
its own scale, and the formulas for choice rules omit irrelevant
additive constants and positive rescalings.

{\small\setlength{\tabcolsep}{4pt}
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.13}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.21}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.23}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.23}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Study
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Input class
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What varies
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Observable restriction
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Conclusion
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\cite{BLG} & Strictly convex \(C^2\) generator & Finite problems and
moment data & Best fit in the second argument &
\(cD_{\rm KL}(p\Vert q)\), \(c>0\) \\
\cite{V} & Convex \(C^1\) generator & Laws and likelihood ratios &
Optimality after changing numeraire & \(cD_{\rm KL}(p\Vert q)\),
\(c\ge0\) \\
\cite{TVV} & Inference operators with the stated regularity and coherence
& Presentations and weights & Invariance under reformulation &
\(D_{\rm KL}(q\Vert p)\) at the final stage \\
\cite{J} & Bregman and scalar divergence representations & Pairs of laws
& Same functional in both classes & KL, even on two points (no
selection) \\
\cite{DKT} & Bayesian divergences & Information sets and priors & Event
independence and scaling & \(D_{\rm KL}(p\Vert q)\) up to scale (Prop.
6) \\
\cite{Zh} & Updating rules & Qualitative comparisons & Updating axioms
including conservatism & \(D_{\rm KL}(p\Vert q)\) \\
\cite{MW00} & Control costs & Finite outcome sets & Symmetry,
monotonicity and decomposition & \(cD_{\rm KL}(q\Vert p)\), \(c>0\) \\
\cite{14} & Finite convex generator & Prior on three fixed sites & One
specified minimum on one slice & \(cD_{\rm KL}(q\Vert p)\), \(c\ge0\) \\
\end{longtable}
}

\subsubsection{2.4 Functional equations, estimation and
control}\label{functional-equations-estimation-and-control}

Radó and Baker \cite{RB} provide a general context for the local Pexider
equation used in §5. Jung, Moslehian and Sahoo \cite{JMS} study
approximate Jensen equations on restricted domains, including conditions
imposed outside bounded regions. Our admissible pairs depend on a
probability normalization. One cannot assume all pairs with large norm
are tested. Section 8 obtains long intervals of translates by canceling
one shared argument. Section 10 uses a second averaging argument in
which the common translation is obtained only after taking limits of
optimizers.

Inverse optimization via optimality residuals is well established
\cite{KWB,BGP}. Convex interpolation \cite{THG} asks which finite lists of
function and gradient data admit a global extension with specified
curvature. In §11 the unknowns are scalar derivative values at
transformed arguments. Since no generator values are observed, ordering
the arguments suffices for interpolation. This explains why a linear
program works here. It gives no general reduction for nonlinear
observations of the optimizer.

In control we use the regularized Bellman framework of Geist, Scherrer
and Pietquin \cite{GSP}. Kim et al.~\cite{Kim} give necessary and
sufficient reward identification conditions for deterministic dynamics
under a maximum-entropy objective. In §12 the kernels may be stochastic
and the data may span multiple environments. Potential transformations
\cite{NHR}, reward compatibility with a policy \cite{CCS}, multiple
experts \cite{Ro} and constrained inverse reinforcement learning \cite{SK}
are direct predecessors of the second stage. The contribution surveyed
from \cite{20} is the separation of a constrained calibration experiment
from subsequent policy inversion, including the effect of recurrent
calibration. The projection in §12 eliminates nuisance values from the
usual equations. Its rank criterion is another expression of the common
reward ambiguity.

\subsection{3. Geometry, orientation and the observable
score}\label{geometry-orientation-and-the-observable-score}

All logarithms are natural. For a finite alphabet and a strictly
positive probability vector \(p\), our conventions are

\[
D_f(q\Vert p)=\sum_i p_i f(q_i/p_i),\qquad
D_{\rm KL}(q\Vert p)=\sum_i q_i\log(q_i/p_i).
\]

We take \(0\log 0=0\) and \(f(0)=\lim_{z\downarrow0}f(z)\), possibly
\(+\infty\). A supporting line at one bounds the generator below, and
Jensen gives \(D_f\ge f(1)=0\). Strict convexity gives equality only for
\(q=p\). All variations of a reference below are over normalized
probability laws.

Translate the middle site to zero and reflect if necessary. Write the
sites as \(s=(-a,0,b)\), where \(a,b>0\), and the target as
\(0\le m<b\). Define

\[
\lambda=\frac b{a+b},\quad \rho=\frac a{a+b},\quad
r=\frac mb,\quad d=1-r,\quad
q(t)=(\lambda t,d-t,r+\rho t),\quad 0<t<d.
\]

The closed segment is obtained by including its endpoints. Indeed
\(v=q'(t)=(\lambda,-1,\rho)\) is orthogonal to both the constant vector
and \(s\). For a positive reference law \(p\), a finite convex generator
\(f\) on \((0,\infty)\) with \(f(1)=0\) and effective rewards \(u\),
consider

\[
F_p(t)=\sum_i p_i f(q_i(t)/p_i),\qquad
\min_{0\le t\le d}\{F_p(t)-u\cdot q(t)\}.
\]

Use the lower semicontinuous endpoint limits. The observer sees a
selected optimizer. The distinction between one selected optimizer and
the whole set of minimizers matters whenever strict convexity is absent.

There are three immediate ambiguities.

\begin{itemize}
\tightlist
\item
  Replacing \(f(z)\) by \(f(z)+A(z-1)\) leaves the divergence identical.
\item
  Replacing \(u\) by \(u+B\mathbf 1+Cs\) adds a constant to the reward
  on the feasible segment.
\item
  Multiplying the entire objective by a positive scalar preserves every
  comparison.
\end{itemize}

The reward contrast is \(K=v\cdot u\). Since \(v^\perp\) is spanned by
\(\mathbf 1\) and \(s\), this is the only scalar of \(u\) visible in the
objective up to constants. If zero rewards and affine generators are
allowed, the identically zero objective rationalizes every feasible
record and determines no unique choice rule.

\subsubsection{3.1 Why three points can be
enough}\label{why-three-points-can-be-enough}

With two distinct sites a specified interior mean determines the entire
feasible law. Every cost therefore predicts the same feasible choice.
Adding a third site creates just one direction in which first-order
conditions can be measured. In the differentiable interior case the
equation is

\[
\sum_i v_i f'(q_i(t)/p_i)=K.
\]

The likelihood ratios in this equation move as \(p\) varies. Thus one
scalar equation at each reference can constrain a function on a full
interval.

\subsubsection{3.2 The projection along a tilt
orbit}\label{the-projection-along-a-tilt-orbit}

Put \((T_\theta p)_i=p_i e^{\theta s_i}/Z_p(\theta)\) with
\(Z_p(\theta)=\sum_i p_i e^{\theta s_i}\). The derivative of
\(\log Z_p\) is the tilted mean. Its derivative is the variance and is
positive. The limiting means are \(-a\) and \(b\). Consequently exactly
one tilt \(q_*=T_{\theta_*}p\) has mean \(m\).

For any feasible law \(q\),

\[
D_{\rm KL}(q\Vert p)-D_{\rm KL}(q_*\Vert p)
=D_{\rm KL}(q\Vert q_*).
\]

The omitted linear term is
\(\sum_i(q_i-q_{*,i})(\theta_*s_i-\log Z_p(\theta_*))=0\). This proves
uniqueness and shows that all references on the same orbit have the same
KL projection. Conversely each positive reference is uniquely
\(T_\theta q(t)\) for one feasible anchor \(q(t)\) and one real
\(\theta\).

For a fixed reward and cost \(\tau D_{\rm KL}\) with \(\tau>0\), the
analogous reduction first replaces \(p\) by the reference proportional
to \(p_i e^{u_i/\tau}\) and then projects. The normalized contrast
\(\kappa=K/\tau\) can be represented by adjusting the middle reference
weight by \(e^{-\kappa}\).

\subsubsection{3.3 A score that also covers
corners}\label{a-score-that-also-covers-corners}

At a fixed candidate and prior let \((x,z,y)\) be the logarithms of the
three candidate-to-reference ratios in site order. Define

\[
h(x)=f'_+(e^x)-f'_+(1),\qquad
[h](x)=[h(x-),h(x)].
\]

A finite convex generator is locally absolutely continuous. Its right
derivative is nondecreasing and right-continuous, and the left
derivative is its left limit. The interval \([h](x)\) is therefore the
subdifferential at \(e^x\) after the constant normalization. There are
at most countably many jumps, since disjoint open jump intervals can
each be assigned a different rational.

\textbf{Lemma 3.1 (interior optimality).} An interior observation is
optimal precisely when

\[
K\in\lambda[h](x)+\rho[h](y)-[h](z). \tag{1}
\]

\textbf{Proof.} Compute the right derivative of the objective along the
segment. The outer arguments increase, the middle decreases, and the
weights \(p_i\) cancel the denominators from the chain rule. This gives
the upper endpoint of the interval on the right minus \(K\). The left
derivative gives the lower endpoint minus \(K\). A convex function has a
minimum there if and only if these endpoints straddle zero. The endpoint
convention extends the comparison to the closed segment. \(\square\)

In particular, substituting right derivatives everywhere at an
individual corner is generally invalid. Below we use an open range of
common shifts to avoid the corners first. For the global-step problem we
will instead pass to limits of the closed graphs in (1).

\subsubsection{3.4 Parameterizing every benchmark
observation}\label{parameterizing-every-benchmark-observation}

Normalize the benchmark to unit KL cost with contrast \(\kappa\). Let
\(t_\kappa(p)\) denote its optimum, and write \(t_*=t_0(p)\). The entire
set of observations has the parameterization

\[
\begin{aligned}
p_i&=q_i(t)\exp(-\theta s_i+\kappa\mathbf1_{\{i=0\}})/Z,\\
Z&=\lambda t e^{a\theta}+(d-t)e^\kappa+(r+\rho t)e^{-b\theta},\\
z&=\log Z-\kappa,\qquad x=z+\kappa-a\theta,\qquad y=z+\kappa+b\theta .
\end{aligned}\tag{2}
\]

Indeed \(\lambda x+\rho y-z=\kappa\) is precisely the benchmark score,
and conversely \(\theta=(y-x)/(a+b)\) recovers (2). The notation \(i=0\)
always refers to the middle site. A positive \(\theta\) tilts the
reference \emph{down} from the anchor after removing the reward. The
correcting tilt of that adjusted reference is positive. We call these
\textbf{upward tests} following \cite{16}. They impose \(0<t<T\) and
\(\theta>0\) for fixed \(0<T\le d\).

For comparison across experiments define

\[
G(t)=\lambda\log t-\log(d-t)+\rho\log(r+\rho t).
\]

It is a strictly increasing bijection onto the line. The equation for
the optimum is \(G(t_\kappa)+\lambda\log\lambda=v\cdot\log p+\kappa\).
In particular \(t_*=G^{-1}(G(t_\kappa)-\kappa)\). When \(m=0\), \(G\)
differs by a constant from the log odds \(L(t)=\log(t/(d-t))\). For
positive \(m\) these coordinates cannot be interchanged without an
estimate.

\subsubsection{3.5 Notation used across
sections}\label{notation-used-across-sections}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.27}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.73}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Symbols
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(a,b,m\) & Left and right spacings and the translated target mean \\
\(\lambda,\rho\) & Outer weights \(b/(a+b),a/(a+b)\) \\
\(r,d,\ell\) & \(m/b\), \(1-r\) and \(\log d\) \\
\(t,T,v\) & Segment coordinate, upper cutoff and tangent
\((\lambda,-1,\rho)\) \\
\(x,z,y\) & Ordered log ratios at the left, middle and right sites \\
\(h,[h]\) & Centered right derivative in log coordinates and its
interval of one-sided values \\
\(G,L\) & Prior-independent part of the KL score and the log odds of
\(t/d\) \\
\(K,\kappa,\tau\) & Candidate contrast, unit-KL benchmark contrast and
positive KL cost scale \\
\(t_\kappa,t_*\) & Rewarded and ordinary benchmark coordinates \\
\(\theta,T_g\) & Correcting tilt parameter in (2) and reference tilt
operator. Upward tests use \(g=-\theta<0\) after adjusting the
reference. \\
\end{longtable}

Symbols in individual constructions are local. The reward contrast \(K\)
is constant across inputs unless feedback is explicitly allowed in §12.

\subsection{4. One fixed mean and a known zero
contrast}\label{one-fixed-mean-and-a-known-zero-contrast}

\subsubsection{4.1 The region available to a
tester}\label{the-region-available-to-a-tester}

For \(\kappa=0\) put

\[
B_\theta=d+r e^{-b\theta},\qquad M_\theta=\lambda e^{a\theta}+\rho e^{-b\theta},
\qquad \ell=\log d .
\]

Strict Jensen gives \(M_\theta>1\) for \(\theta\ne0\). At each positive
\(\theta\), varying \(t\) over \((0,T)\) gives precisely

\[
B_\theta<e^z<B_\theta+T(M_\theta-1). \tag{3}
\]

Two facts will account for the global reach of the experiment. First,
every fixed \(z>\ell\) is available at all sufficiently large tilts.
Second, every \(x<0\) occurs. For the latter choose \(\lambda t<e^x\)
with \(0<t<T\). Then

\[
e^{z-a\theta}=\lambda t+(d-t)e^{-a\theta}+(r+\rho t)e^{-(a+b)\theta}
\]

decreases from one to \(\lambda t\). At that test \(z>\ell\) and
\(y>0\), since the largest of the nonconstant ratios of \(p\)-weighted
mean one exceeds one. For \(m=0\) the value \(z=0\) is available as a
limit from above. Figure 1 shows how the three ranges move as the tilt
increases.

\begin{figure}[htbp]\begin{minipage}{\linewidth}
\centering \includegraphics{ranges.png}\par\smallskip\raggedright\small \textbf{Figure 1.} For \(a=b=1\), \(m=1/4\) and \(T=2/5\), the lower and
upper boundaries of the middle band are \(\log B_\theta\) and
\(\log(B_\theta+T(\cosh\theta-1))\). Translate this band by \(-\theta\)
and \(+\theta\) for the outer arguments. At a given tilt the three
positions correspond to the same \(t\), so one cannot pick independently
within the bands. The lower middle boundary approaches \(\ell\) from
above.
\end{minipage}\end{figure}

\textbf{Theorem 4.1 (\cite{14}, Theorem 1 and Corollary 3).} Fix
\(0<T\le d\) and take both benchmark and candidate contrasts equal to
zero. For a finite convex normalized \(f\), agreement in the sense of
rationalization on any dense subset of

\[
\{p>0:\ \textstyle\sum p_i=1,\ p\cdot s<m,\ t_*<T\}
\]

is equivalent to \(f(u)=cu\log u+A(u-1)\) with \(c\ge0\). In particular
\(D_f=cD_{\rm KL}\) on every finite alphabet with positive reference.
Uniqueness in a single tested instance implies \(c>0\).

\textbf{Proof.} For an arbitrary fixed interior competitor its cost and
the cost of the benchmark vary continuously with \(p\). The latter
follows from §3.4. Pass the inequality to all tests before
differentiating. For fixed \(\theta\) the three arguments in (2) are
translates of \(z\). Except at countably many \(z\) in (3), equation (1)
gives

\[
\lambda h(z-a\theta)+\rho h(z+b\theta)=h(z).
\]

Take right limits within (3), including the lower endpoint if needed.
Compare two tests with first argument \(-X\), middle arguments \(z\) and
\(0\), and respective tilts \((X+z)/a\) and \(X/a\). For every fixed
\(z>\ell\) and all sufficiently large \(u=bX/a\) we obtain

\[
h(u+z/\rho)-h(u)=h(z)/\rho. \tag{4}
\]

For \(z>0\) iterate on an arithmetic progression. Monotonicity bounds
the value between adjacent terms, so \(h(v)/v\to h(z)/z\) as
\(v\to\infty\). This is the same limit \(c\) for every \(z>0\). If
\(\ell<z<0\), telescope (4) backward from \(u_0+n|z|/\rho\) to \(u_0\)
and divide by \(n\) to obtain \(h(z)=cz\). The second range fact now
supplies every remaining negative argument from the original equation.
Integrating the right derivative gives the formula with \(A=f'_+(1)-c\).
The affine part cancels and §3 proves the converse. At zero scale all
points tie. \(\square\)

The extension to larger alphabets here is an identity of generators. It
does not require proving that every higher-dimensional observation
scheme contains the tested segment.

\subsubsection{4.2 A short smooth proof and what it leaves
out}\label{a-short-smooth-proof-and-what-it-leaves-out}

The full theorem of \cite{14} permits arbitrary distinct sites and one
interior mean. Here we prove the core identification phenomenon directly
for sites \((-1,0,1)\), mean zero and a twice continuously
differentiable generator.

\textbf{Proposition 4.2.} If the KL projection minimizes \(D_f\) for
every positive reference in this experiment, then
\(f(z)=cz\log z+A(z-1)\) with \(c\ge0\).

\textbf{Proof.} Write the anchor as \((w,1-2w,w)\) with \(0<w<1/2\).
Tilt by \(u>0\). The normalizer \(Z=1+2w(\cosh u-1)\) ranges over
\((1,\cosh u)\). With the uncentered score \(h_0(x)=f'(e^x)\) and
\(x=\log Z\), stationarity at the anchor gives

\[
h_0(x+u)+h_0(x-u)=2h_0(x),\qquad 0<x<\log\cosh u.
\]

For each fixed \(u>0\) let \(x\downarrow0\). Then
\(h_0(u)+h_0(-u)=2h_0(0)\). Differentiating this identity in \(u\) gives
\(h_0'(u)=h_0'(-u)\). Now differentiate the displayed stationarity
equation in \(x\) on its open interval and take the same limit. It
follows that \(h_0'(u)+h_0'(-u)=2h_0'(0)\). Hence \(h_0'\) is constant
on the line. Convexity makes its value \(c\) nonnegative. Integrating
\(f'(z)=c\log z+h_0(0)\) and imposing \(f(1)=0\) proves the claim.
\(\square\)

The endpoint argument differentiates the identity on an open set before
approaching zero. Merely knowing the identity at zero would yield
oddness of the centered score and permit, for instance, a cubic. The
comparison (4) replaces differentiation by finite increments and
controls functions with jumps.

\subsubsection{4.3 Failed designs and a measurable
reduction}\label{failed-designs-and-a-measurable-reduction}

The following two failures are \cite[Proposition 4]{14}. A finite
collection of benchmark ratios has an upper bound \(R>1\). The generator
\(u\log u+(u-R)_+^2\) preserves all its fits since the added term is
nonnegative and vanishes at the fitted ratios. If \(m>0\) and only
\(p\cdot s\ge m\) is used, the smallest ratio at the ordinary fit is
\(q_+/p_+\ge r\). Adding \((r-u)_+^2\) now works for infinitely many
priors. Both constructions retain strict convexity. Reflection handles
the opposite direction for a negative target, and either direction works
for a middle target.

There is a useful transfer to a fixed measurable partition \cite[Proposition 4]{17}. Let \(P_i\) be probability measures supported on
disjoint cells \(A_i\), with the statistic constant at \(s_i\) there.
Set \(P_p=\sum p_iP_i\). Suppose the admissible laws \(Q\) are
equivalent to \(P_p\), have the required mean and include each \(P_w\)
with feasible positive masses. With \(w_i=Q(A_i)\), conditional Jensen
yields

\[
\int f(dQ/dP_p)\,dP_p\ \ge\ \sum_i p_i f(w_i/p_i).
\]

An affine lower support makes the integral meaningful and each mixture
competitor attains equality at its own masses. Thus the masses of an
existing minimizer solve the finite problem. The observed middle mass
determines the other two. This argument needs the mixture competitors.
Without them the lower bound need not be attainable and the induced mass
cost may be different.

\subsection{5. An unknown but common
reward}\label{an-unknown-but-common-reward}

\subsubsection{5.1 Local affinity and global
coverage}\label{local-affinity-and-global-coverage}

Here the benchmark contrast is \(\kappa\) and the candidate contrast is
\(K\). Being able to absorb \(\kappa\) into a KL reference does not
allow us to remove \(K\) from (1).

\textbf{Lemma 5.1 (local equation, \cite{16}, Lemma A).} On a rectangle
\((0,T)\times I\) of tests in (2) where \(M_\theta-e^\kappa\) never
vanishes, rationalization makes \(h\) affine on each of the three
argument ranges. All slopes are equal. Intercepts agree where the
intervals intersect.

\textbf{Proof.} The determinant for \((t,\theta)\mapsto(x,y)\) is
\((a+b)(M_\theta-e^\kappa)/Z\). Its image is open and connected. On it
\(z=\lambda x+\rho y-\kappa\). Shift both \(x,y\) by the same small
positive amount avoiding all jumps of the three terms, then take the
right limit. We get

\[
\lambda h(x)+\rho h(y)=K+h(\lambda x+\rho y-\kappa). \tag{5}
\]

On a small rectangle around a point use increments \(u/\lambda\) in
\(x\) and \(w/\rho\) in \(y\). The mixed difference of the left side is
zero. Thus \(g(v)=h(z+v)-h(z)\) satisfies \(g(u+w)=g(u)+g(w)\) locally.
Choose a positive increment within the permitted radius. Subdivision and
repeated addition determine \(g\) at rational multiples in the smaller
symmetric interval and monotonicity fills in the interval. The result is
linear. Single increments in (5) transfer its slope to the other
arguments. The common slope is locally constant on a connected set.
Subtract the linear part on each projected interval to get a locally
constant, hence constant, remainder. \(\square\)

\textbf{Theorem 5.2 (\cite{16}, Theorems 1 and 3).} The complete list for
upward tests with any fixed \(T>0\), \(T\le d\), is

\[
f(u)=cu\log u+A(u-1)+J(u-1)_+,\qquad c,J\ge0,
\]

with the following restrictions.

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Benchmark & Geometry & Candidate \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\kappa\ne0\) & Any & \(J=0,\ K=c\kappa\) \\
\(\kappa=0\) & \(m>0\) & \(J=K=0\) \\
\(\kappa=0\) & \(m=0\) & \(K=-\lambda J\) \\
\end{longtable}

For all positive references the last row also requires \(K=-\rho J\).
Thus a positive hinge remains in the full experiment only at a symmetric
middle target.

\textbf{Proof for ordinary projections.} The two outer ranges are the
negative and positive half-lines by §4, continuity at zero tilt and
divergence of \(y\) at infinity. Their intercept difference is a
nonnegative jump \(J\). Integration gives the claimed hinge. If \(m>0\),
the derivative of \(Z\) at zero tilt is \(-m\), and \(Z\) eventually
tends to infinity for each positive \(t\). Hence the middle interval
straddles zero and identifies the intercepts. If \(m=0\), strict Jensen
gives \(z>0\) at every nonzero tilt. The intercept contribution in (5)
is \(-\lambda J\) for upward tests and \(-\rho J\) in the other
direction. For nonzero upward tilts we have \(x<0<z,y\), so the
positive-part term contributes \(J(\rho-1)\) to the derivative. For the
other direction \(y<0<z,x\) gives \(J(\lambda-1)\). These values equal
the respective reward contrasts \(K\), so subtracting \(K\) gives zero
in (1). At zero tilt the hinge sum equals \(|t'-t|\) for a competitor
\(q(t')\) against \(q(t)\), so \(|K|\le J\) suffices. This proves
necessity and sufficiency in both ordinary cases.

\textbf{Proof for negative contrast.} For \(\kappa<0\),
\(M_\theta-e^\kappa>0\). At zero tilt both outer arguments equal

\[
w(t)=\log(1+(d-t)(e^\kappa-1)).
\]

This is strictly increasing in \(t\). At fixed \(t\), \(x\) decreases
and \(y\) increases since their derivatives in \(\theta\) are
\(-p\cdot s-a\) and \(b-p\cdot s\). Their limits at infinity are
\(\log(\lambda t)\) and \(+\infty\). The two outer ranges are therefore
\((-\infty,w(T))\) and \((w(0),\infty)\). They overlap and cover the
line. Substituting the single affine formula gives \(K=c\kappa\).

\textbf{Proof for positive contrast.} The determinant changes sign
exactly once, at the positive root \(\beta\) of \(M_\beta=e^\kappa\), by
strict increase on the positive axis. There \(Z\) loses its dependence
on \(t\). Call the three arguments \(x_\beta,z_\beta,y_\beta\).
Directly,

\[
x_\beta<z_\beta=\log(d+r e^{-b\beta-\kappa})\le0
\le w(T)<w(0)<y_\beta .
\]

The first inequality follows from \(M_\beta<e^{a\beta}\) and the last
from \(e^{y_\beta}=de^{\kappa+b\beta}+r\). On \((0,\beta)\) the outer
intervals are \((x_\beta,w(0))\) and \((w(T),y_\beta)\). The middle
interval approaches \(z_\beta\) inside the first. All three affine
formulas coincide, say with \(A_0(x)=cx+C\), and \(K=c\kappa\) follows
here.

On \((\beta,\infty)\) the middle interval contains \((z_\beta,\infty)\)
and overlaps the first region. Its formula must be \(A_0\). The right
argument exceeds \(y_\beta\), so it too uses \(A_0\). Equation (5) now
determines the left argument down to \(-\infty\) as \(t\) approaches
zero. The missing point \(x_\beta\) follows by right continuity. No
derivative was taken at the singular tilt. In both nonzero cases the
candidate objective is the benchmark multiplied by \(c\) up to a
constant, proving sufficiency. \(\square\)

At \(c=0\) and \(J>0\) the ordinary nonzero-tilt observations lie on
local affine pieces with zero objective slope. Uniqueness fails there,
even though it holds at a feasible prior in the symmetric case because
\(J|t'-t|-K(t'-t)>0\) for \(t'\ne t\). A statement about uniqueness at
\emph{one unspecified prior} therefore needs care.

\subsubsection{5.2 An explicit observational
equivalence}\label{an-explicit-observational-equivalence}

Start with ordinary unit KL and zero reward on \(q=(w,1-2w,w)\) at the
symmetric middle target. Let \(J>0\) and add \(J\lVert q-p\rVert_1/2\)
to the cost and \(J/2\) to the middle reward.

Let \(p_-\le p_+\) and \(g=\sqrt{p_-p_+}\). The unmodified optimum has
\(w_*=g/(p_0+2g)\). Since \(p_0+2g\le1\), we have \(w_*\ge p_-\) and
\(1-2w_*\ge p_0\). Only the right coordinate can decrease relative to
the prior. For every feasible \(w\),

\[
\frac J2\lVert q-p\rVert_1-\frac J2(1-2w)
\ge J(p_+-w)-\frac J2(1-2w)=J(p_+-1/2).
\]

Equality holds at \(w_*\). The additional term is minimized at the same
point, preserving the unique KL optimizer. Interchanging the outer
labels proves the other ordering. The classification in \cite{16} shows
that equal spacing and a middle target are necessary for this
compensation with a nonzero total variation term across all positive
priors. This ambiguity lies outside the three elementary symmetries of
§3.

The hinge identity \(\sum p_i(q_i/p_i-1)_+=\lVert q-p\rVert_1/2\)
explains the coefficient. With only upward tests, unequal outer spacings
still admit compensation. If a second geometry has a different
\(\lambda\), the two equations for \(K\) remove the hinge only if the
contrasts really are common. For example \(u=(-J,0,0)\) has
\(K=-\lambda J\) in every geometry, and so can compensate the same hinge
across centered upward experiments.

For comparison, \cite[Corollary 2]{16} studies two ordinary projections
on the same labeled actions with a common reward vector and \textbf{all}
positive priors. For two three-site statistics with
\(\mathbf1,s^{(1)},s^{(2)}\) independent, if either experiment is
asymmetric or has a noncentral target, Theorem 5.2 eliminates the hinge.
Both contrasts then vanish, so the reward lies in the intersection of
the two spans of \(\mathbf1,s^{(j)}\), which consists of constants. This
additional conclusion uses both directions of testing.

\subsubsection{5.3 Recovering a scale by
intervention}\label{recovering-a-scale-by-intervention}

For the symmetric design write the choice as \((w,1-2w,w)\). With a KL
cost of scale \(\tau>0\), differentiation yields

\[
\log\frac{w^2p_0^2}{(1-2w)^2p_-p_+}
=\frac{u_- -2u_0+u_+}{\tau}=\frac{2K}{\tau}.
\]

Let \(M\) denote the left side. Add a known bonus \(B\ne0\) to the
middle action at the same prior, holding all other effective rewards
fixed. The new value \(M'\) satisfies \(\tau=-2B/(M'-M)\). For example
at the uniform prior with zero reward one has \(w=1/3\). A middle bonus
\(B=\log 2\) with \(\tau=1\) gives \(w=1/4\), so the difference is
\(-2\log 2\).

Write \(M,M'\) for the exact quantities and \(\widehat M,\widehat M'\)
for the measurements. If each measurement is in error by at most
\(\epsilon\), the denominator is in error by at most \(2\epsilon\). As
long as \(2\epsilon<|M'-M|\), the relative error of the recovered scale
is bounded by

\[
\frac{2\epsilon}{|M'-M|-2\epsilon}.
\]

Here \(|M'-M|\) is the true separation. For a nonzero measured
difference \(\widehat\Delta=\widehat M'-\widehat M\) one can instead use
the directly computable bound

\[
\left|\frac{\widehat\tau}{\tau}-1\right|
=\frac{|\widehat\Delta-(M'-M)|}{|\widehat\Delta|}
\le\frac{2\epsilon}{|\widehat\Delta|}.
\]

Small interventions can be poorly conditioned even under the correct
model. The bound is deterministic and assumes no change of continuation
values.

More generally write \(A_p(t)=D_{\rm KL}(q(t)\Vert p)\). For a known
bonus vector \(B\) the change in \(A'_p\) is \(v\cdot B/\tau\). Since
the prior terms cancel at a common prior, the scale equals
\(v\cdot B/[G(t')-G(t)]\) whenever the numerator is nonzero. An
intervention in the span of \(\mathbf1,s\) carries no scale information.
A nonzero generating contrast in Theorem 5.2 need not itself be known in
physical units.

If an uncontrolled extra contrast \(e\) accompanies the bonus, the naive
scale divided by the true scale is \((v\cdot B)/(v\cdot B+e)\). Thus
\(|e|\le D<|v\cdot B|\) gives relative error at most
\(D/(|v\cdot B|-D)\). Section 12 obtains such a \(D\) from transition
laws.

\subsection{6. Anchored invariance and the lattice
criterion}\label{anchored-invariance-and-the-lattice-criterion}

Let \(R\) be a rule selecting an interior minimizer of the same finite
convex divergence at each positive reference and fixing every positive
feasible reference. One can ask for any of the following observations.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.29}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.71}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Test
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Quantifiers
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Agreement with KL & \(R(p)\) equals the KL projection for every \(p\) \\
A single global step & \(R(T_\delta p)=R(p)\) for every \(p\) and one
fixed \(\delta\ne0\) \\
Tests from anchors & \(R(T_\delta q(t))=q(t)\) for all anchors and
specified \(\delta\) \\
Vanishing local oscillation & Fitted log odds vary by a vanishing amount
on distant unit intervals of the negative half-orbit \\
\end{longtable}

The global step implies invariance under \(\delta\mathbb Z\) by
iteration in both directions, because each tilt is invertible. A lattice
is discrete. Iteration alone cannot yield invariance under every real
step. The conclusion of \cite{17} uses the common convex objective and
feasible-input normalization to force a nonnegative multiple of KL even
from this one global step.

With tests initiated only at anchors, a point reached after one step
generally has the wrong mean to serve as the next anchor. The study in
\cite{17} classifies additive subgroups of tested tilts and gives a
finite interval test in the lattice case. The question is about the
range of arguments of \(f\) actually tested. Replacing the anchored
quantifier by the global one loses this information.

A simple selector illustrates the limitation of the functional identity
by itself. For \(p=T_u q(t)\) define

\[
R(p)=q\!\left(L^{-1}(L(t)+\epsilon\sin(2\pi u/\delta))\right),
\qquad L(t)=\log\frac{t}{d-t}.
\]

For \(\epsilon\ne0\) this rule fixes anchors and is invariant under the
global step \(\delta\), yet fails agreement with KL. A zero divergence
permits every selector, consistent with the zero-scale exception. Strict
convexity or another nondegeneracy requirement is necessary to identify
the selector itself.

\subsubsection{6.1 What a lattice samples}\label{what-a-lattice-samples}

Require the anchor itself to minimize at \(T_g q(t)\) for all \(0<t<d\)
and all \(g\) in an additive subgroup. Dense subgroups work by Theorem
4.1 and continuity of the comparison inequality. More generally, any set
of tilts dense on the negative half-line suffices \cite[Theorem 1]{17}. A
subgroup without arbitrarily small positive elements is either zero or
generated by its least positive element, since a sequence converging to
a positive infimum must eventually be constant by taking differences.
The zero group imposes no restriction by Jensen. For \(h_0\mathbb Z\),
\(h_0>0\), set

\[
\alpha=ah_0,\quad\beta=bh_0,\quad D=\alpha+\beta,\quad U=\lambda d,\quad C=1-U.
\]

As \(t\) increases, the normalizer of either nonzero tilt increases
strictly by convexity of the exponential. For \(g=-kh_0\), \(k\ge1\),
the smallest ratio is the left one. For \(g=kh_0\) it is the right one.
Evaluating at the two endpoints gives the open intervals

\[
\begin{aligned}
I_k&=(d e^{-k\alpha}+r e^{-kD},\ U+C e^{-kD}),\\
I'_k&=(r+d e^{-k\beta},\ C+U e^{-kD}),\\
V&=(0,d)\cap\bigcup_{k\ge1}(I_k\cup I'_k).
\end{aligned}\tag{6}
\]

All other ratios are at least \(d\) since the middle normalizer is at
least \(d\) and the largest ratio exceeds one.

\textbf{Theorem 6.1 (\cite{17}, Theorem 2, classification).} A nonzero
lattice identifies the KL form precisely when \(m>0\), \(a/b\) is
irrational and \(V\) is dense in \((0,d)\).

\textbf{Proof of Theorem 6.1.} We give the counterexamples here and
prove sufficiency in §6.2.

\textbf{Failure mechanisms.} With rational spacing ratio choose a common
period \(p_0\) dividing both \(\alpha,\beta\) in integer multiples. Use
\(h(x)=x+\epsilon\sin(2\pi x/p_0)\) with \(0<2\pi\epsilon<p_0\).
Integration of \(h(\log u)\) gives a normalized strictly convex
generator. At each tested triple the periodic contributions cancel. For
a gap in the closure of \(V\), perturb the KL generator by a nonzero
smooth bump supported compactly in that gap with sufficiently small
second derivative to keep strict convexity. None of the tested
derivatives changes. When \(m=0\) both upper endpoints at \(k=1\) are
below \(d=1\) and bound all the later ones. This always leaves a gap.

\subsubsection{6.2 Why the two periods are
forced}\label{why-the-two-periods-are-forced}

The following argument reconstructs \cite[Lemma 2.1]{17}. We retain the
normalized score \(h\). At negative steps the common right-limit
argument in §4 yields

\[
h(z)=\lambda h(z-k\alpha)+\rho h(z+k\beta),\qquad
d+r e^{-k\beta}<e^z<Ue^{k\alpha}+Ce^{-k\beta}. \tag{7}
\]

At positive steps interchange the shifts to \(+k\alpha,-k\beta\) and use
\(e^{z-k\beta}\in I'_k\). Put \(\Delta_s h(x)=h(x+s)-h(x)\) and
\(E=\Delta_D h\). Comparing \((k,z)\) and \((k+1,z+\alpha)\) in (7)
gives

\[
\Delta_\alpha h(z)=\rho E(z+k\beta),\qquad 0<z<k\alpha+\log U .
\]

The same comparison starting at \(k+1\) gives \(E(X+\beta)=E(X)\) for
every sufficiently large \(X\). Indeed choose an integer \(k\) strictly
between \((X-\log U)/D\) and \(X/\beta\) and put \(z=X-k\beta\). The
interval of possible integers grows without bound. Extend this tail
periodically to a function \(E_0\) on the line.

For positive \(z\) take \(k\) large to get
\(\Delta_\alpha h(z)=\rho E_0(z)\). Far to the right,
\(\Delta_\beta h(z+\alpha)=\lambda E_0(z)\). Applying \(\Delta_\alpha\)
to the latter gives zero on the left because differences commute and
\(\Delta_\beta E_0=0\). Thus \(E_0\) has both periods, first on the tail
and then everywhere. It is constant even for commensurable shifts. For
large \(x<y<x+\alpha\) compare
\(h(x+n\alpha),h(y+n\alpha),h(x+(n+1)\alpha)\) in order. Dividing by
\(n\) traps \(\rho E_0(y)\) at \(\rho E_0(x)\). Chaining overlapping
intervals proves constancy.

Write \(c=E_0/D\ge0\). The identities \(\rho D=\alpha\) and
\(\lambda D=\beta\) imply that \(h(z)-cz\) has both periods on the tail.
Its periodic extension \(P\) is bounded and right-continuous. The
function \(M(z)=cz+P(z)\) is nondecreasing by translating any two points
to the tail. For \(y<\log U\) use \(z=y+k\alpha\) in (7) with \(k\)
large. Both larger arguments are in the tail, and \(M\) satisfies the
same identity, so \(h(y)=M(y)\). For fixed \(z>\ell\), (7) at large
\(k\) now uses two known outer values. Consequently

\[
h=M\quad\text{on }(-\infty,\log U)\cup(\ell,\infty). \tag{8}
\]

If \(\alpha/\beta\) is irrational, right continuity and density make
\(P\) constant. Sufficiency assumes \(m>0\). Then \(\ell<0\), so (8)
gives \(P(0)=M(0)=h(0)=0\). For a ratio in \(V\), the two larger ratios
exceed \(d\) and the score equation supplies the missing value of \(h\).
Density and right continuity then give the affine formula everywhere.
Integration completes the proof of Theorem 6.1. \(\square\)

\subsubsection{6.3 A finite calculation with an infinite input
requirement}\label{a-finite-calculation-with-an-infinite-input-requirement}

Choose \(N\) with the lower endpoints of \(I_N,I'_N\) below \(U,C\)
respectively. This is possible since \(r<C\). For \(k\ge N\) all
intervals of the first family contain \(U\) and those of the second
contain \(C\). Their unions are \((0,U+C e^{-ND})\) and
\((r,C+U e^{-ND})\). The closure test reduces to covering \([0,d]\) by
the closures of these two intervals and the earlier intervals. Touching
endpoints cause no loss. This calculation certifies the \emph{design}.
It does not replace the observations at every multiple by observations
at the first \(N\) multiples.

For instance, if \(r=U\) then \(d=C\) and the two limiting intervals
already meet. Solving \(r=\lambda(1-r)\) gives \(m=b^2/(a+2b)\). Every
positive step works at this target for irrational spacing ratio. For
\(r<U\), \(C<d\) leaves a gap above both limiting upper endpoints for
sufficiently large steps. For \(r>U\) a gap between \(U\) and
\(\min(r,d)\) remains for sufficiently large steps. These conclusions
concern the anchored design only.

\subsection{7. From one global step to all
projections}\label{from-one-global-step-to-all-projections}

\textbf{Theorem 7.1 (\cite{17}, Theorem 3).} Suppose a selector of
interior optima of a common finite convex divergence at every positive
reference fixes every positive feasible law. If \(R(T_{h_0}p)=R(p)\)
everywhere for one \(h_0\ne0\), the generator has the KL form of Theorem
4.1. Unless the generator is affine, \(R\) equals the KL projection
everywhere.

\textbf{Proof.} Section 7.1 constructs a common displacement, §7.2
treats positive means and §7.3 handles ties at a middle target and
completes both cases. Invert the step if needed. Global iteration gives
every lattice anchor test. By (8), if \(c=0\) then \(M\) is monotone
periodic, hence constant, and monotonicity traps \(h\) at that constant.
Suppose \(c>0\). We must show that the periodic remainder in (8) is
constant without assuming irrationality or strict convexity.

\subsubsection{7.1 Comparing fits that start away from the
constraint}\label{comparing-fits-that-start-away-from-the-constraint}

For \(p=T_gq(t)\) write \(R(p)=q(w)\) and \(l_i=\log(q_i(w)/q_i(t))\).
By (8), boundedness of \(P\) and local boundedness of \(h\) on the
remaining compact interval \([\log U,\ell]\),
\([h](x)\subset cx+[-B,B]\) for some finite \(B\). Since the normalizer
and tilt cancel in (1),

\[
c|\lambda l_-+\rho l_+-l_0|\le2B.
\]

All three signed contributions have the same weak sign, so
\(|\log(w/t)|\le2B/(c\lambda)\). Fix real \(u,x\) and let

\[
t_j=e^{x+au-j\alpha}/\lambda,\qquad g_{j,n}=u-(j+n)h_0\quad(n\in\mathbb Z).
\]

For each large \(j\), every one of these references from the same anchor
has the same fit \(q(w_j)\). Extract a subsequence with
\(\log(w_j/t_j)\to\omega\). The corrections converge to
\((\omega,0,\chi\omega)\) where \(\chi=\mathbf1_{\{m=0\}}\). For fixed
\(n\) the log normalizer tends to \(z_n=\log(d+e^{x+n\alpha})\). The
outer arguments go to opposite infinities and the middle argument tends
to \(z_n>\ell\). Thus we can use \(M\) in all three graphs for large
\(j\).

Translate the left argument by \((j+n)\alpha\) and the right by
\(-(j+n)\beta\). Their linear changes cancel and their periodic terms
are unchanged, including left limits. Equation (1) gives in the limit

\[
[M](z)\cap\{\lambda[M](z+au+\omega)+\rho[M](z-bu+\chi\omega)\}\ne\varnothing
\quad(z=z_n). \tag{9}
\]

Here braces group the interval sum. Closedness follows by bounding a
graph value between the function values at nearby points on either side
and then taking one-sided limits. The translated arguments converge, so
graph values have convergent subsequences for each \(n\). Only
\(\omega\) must be common, and it was fixed before taking these further
subsequences.

Subtracting \(n\alpha\) from all arguments preserves (9), giving it at
\(S_n(x)=\log(e^x+de^{-n\alpha})\) and hence at \(x\) by sending \(n\)
to positive infinity. At the other end \(z_n\downarrow\ell\) as
\(n\to-\infty\). The middle graph approaches the single right value, so

\[
M(\ell)\in\lambda[M](\ell+au+\omega)+\rho[M](\ell-bu+\chi\omega). \tag{10}
\]

\subsubsection{7.2 When the displacement is uniquely
determined}\label{when-the-displacement-is-uniquely-determined}

If (10) determines \(\omega\) uniquely for a given \(u\), it is
independent of \(x\). Away from countably many points, (9) at \(x\)
becomes an equality of ordinary values. Subtract the linear parts and
integrate over one \(\alpha\)-period. Translation preserves the integral
and \(c(\lambda+\rho\chi)>0\), so \(\omega=0\). The periodic part is now
the convex combination of two translates with its own \(L^2\) norm. For
vectors \(X,Y\) the squared norm of \(\lambda X+\rho Y\) equals the
weighted sum of squared norms minus \(\lambda\rho\lVert X-Y\rVert^2\).
Thus both translates coincide with \(P\) almost everywhere, and right
continuity upgrades this to equality everywhere. In particular \(au\) is
a period.

For \(m>0\) we have \(\chi=0\). Fix \(u\) and put
\(\Phi(x)=M(x)-\rho M(x-bu)\). Compare (9) at \(x\) and \(S_n(x)>x\)
with their common displacement. Outside a countable set the middle and
right graphs are singletons in both equations, because \(S_n\) is
strictly increasing. The left intervals are ordered, so
\(\Phi(x)\le\Phi(S_n(x))\) and right continuity extends the inequality
everywhere. Iteration adds \(de^{-n\alpha}\) in exponential coordinates.
Stop upon first reaching or exceeding any specified \(y>x\) and let
\(n\) increase. This proves

\[
M(y)-M(x)\ge\rho[M(y-bu)-M(x-bu)]
\]

for every \(u\). A flat interval would force every translate to be flat.
Taking \(x\uparrow y\) shows that any jump would force a jump at every
point. Both are impossible. Hence \(M\) is continuous and strictly
increasing, (10) has a unique displacement, and every \(au\) is a
period.

\subsubsection{7.3 Why ties cannot preserve a periodic
component}\label{why-ties-cannot-preserve-a-periodic-component}

For \(m=0\), \(\ell=0\) and \(\chi=1\). Suppose \(P\) is nonconstant.
Its period group must have a least positive element \(p_0\) by the
subgroup argument of §6. Set

\[
G_u(y)=\lambda M(y+au)+\rho M(y-bu),\qquad
J_u=\{y:M(0)\in[G_u](y)\}.
\]

This is a nonempty compact interval by monotonicity, the limits at
infinity and graph closedness. Its interior has constant value \(M(0)\).
Equation (10) requires \(\omega\in J_u\).

If \(J_0=[A,B]\) has positive length \(l\), then \(l\le p_0\) since
\(M(y+p_0)=M(y)+cp_0\). Put \(u=l/(a+b)\). At \(y_0=A+bu=B-au\) the two
arguments are the endpoints. Below \(y_0\) one argument is below \(A\)
and the other below \(B\), giving a strict deficit. Above \(y_0\) even
the left limit is strictly greater than \(M(0)\) by comparison at an
intermediate point. Hence \(J_u\) is a singleton and \(0<au<p_0\) is a
period, impossible.

Otherwise \(J_0=\{0\}\). For \(0<u<p_0/a\) no \(J_u\) can be a
singleton. On its interior each nondecreasing summand before weighting
is constant. These two constants vary locally constantly with \(u\)
because a closed subinterval strictly inside the interior stays in the
same two flat pieces for all sufficiently small changes of \(u\). Its
weighted value remains \(M(0)\), so it stays in the new interval.
Connectedness makes the pair independent of \(u\). Now
\(J_u\subset[-au,bu]\), since beyond those endpoints both arguments lie
strictly on one side of zero. Taking \(u\downarrow0\) and using right
continuity bounds both constants above by \(M(0)\). Their weighted
average forces equality, contradicting \(J_0=\{0\}\). This proves
constancy of \(P\) also in the centered case.

Finally fix any fit \(q(w)\) and send its reference to \(T_{-kh_0}p\).
The fit is unchanged. Its left ratio tends to \(\lambda w<U\), and its
other ratios tend to infinity. Equation (8) now makes stationarity
exactly KL stationarity for large \(k\). The KL projection is constant
along the orbit, so the original fit is the KL projection. Theorem 4.1
fills any missing generator interval. \(\square\)

The proof uses interiority to send two strictly positive fitted masses
into the large-ratio region. A convention allowing boundary selectors in
the general model cannot silently remove this hypothesis from the
theorem.

\subsection{8. How prior selection changes quantitative
identification}\label{how-prior-selection-changes-quantitative-identification}

\subsubsection{8.1 Geometry of the forward
error}\label{geometry-of-the-forward-error}

Assume \(0<\mu\le zf''(z)\le H\) on the positive axis. For \(L\) as
above,

\[
F_p''(t)=\sum_i\frac{v_i^2}{p_i}f''(q_i(t)/p_i),\qquad
L'(t)=\frac1t+\frac1{d-t}.
\]

The sum \(\sum_i v_i^2/q_i(t)\) is
\(\lambda/t+1/(d-t)+\rho^2/(r+\rho t)\). Its last term is at most
\(\rho/t\). Consequently

\[
\mu\lambda L'(t)\le F_p''(t)\le H L'(t).
\]

If \(\widehat t\) minimizes the rewarded objective, integration yields

\[
\mu\lambda |L(t)-L(\widehat t)|
\le |F_p'(t)-K|
\le H|L(t)-L(\widehat t)|.
\]

These constants do not involve the prior. The estimate converts a
discrepancy between two choices to a residual in one stationarity
equation. Controlling the entire cost derivative from many such
residuals is the inverse step in \cite{18}.

The lower bound also proves interiority for every finite contrast.
Integrating from a fixed interior point forces the derivative to diverge
with opposite signs at the endpoints. In the inverse direction we can
drop the lower bound if an interior solution is given. We will take
\(f\in C^2\) and \(0\le uf''(u)\le H\) with \(H>0\). Then the normalized
\(h\) is nondecreasing and \(H\)-Lipschitz.

\subsubsection{8.2 From fitted choices to a global derivative
estimate}\label{from-fitted-choices-to-a-global-derivative-estimate}

\textbf{Theorem 8.1 (\cite{18}, Theorem 3 and Propositions 4--5).} Fix
\(\kappa\in\mathbb R\). Let \(f\) be a finite convex \(C^2\) generator
with \(f(1)=0\) and \(0\le uf''(u)\le H\) for all \(u>0\), where
\(H>0\). Let the candidate contrast \(K\) be common to all references.
Suppose selected interior candidate choices satisfy

\[
|L(\widehat t)-L(t_\kappa)|\le\xi
\]

at every positive prior. For \(\eta=H\xi\) there is \(c\in[0,H]\) such
that

\[
|K-c\kappa|\le3\eta,\qquad \sup_{x\in\mathbb R}|h(x)-cx|\le6\eta/\lambda . \tag{11}
\]

On the restricted set
\(\mathcal Q_{\kappa,T}=\{p:p\cdot s<m,\ t_\kappa<T\}\) the same
estimates hold for every \(T\) if \(\kappa\ge\lambda\ell\). Below that
threshold no pair of finite linear constants independent of \(T\) works
on these sets.

\textbf{Proof.} We prove the estimates in §8.2 and the necessity of the
threshold for uniform constants in §8.3.

\textbf{Common estimate.} By §8.1, each benchmark triple satisfies

\[
|\lambda h(x)+\rho h(y)-h(z)-K|\le\eta . \tag{12}
\]

For fixed \(z>\ell\), as \(\theta\to\infty\) the endpoint normalizers in
(2) tend to \(de^\kappa\) and infinity. Thus the target
\(Z=e^{z+\kappa}\) is reached with
\(t\le e^{z+\kappa-a\theta}/\lambda\to0\). The original mean is below
\(m\) eventually. Indeed, at any fixed tilt greater than \(-\kappa/b\)
the limiting mean as \(t\to0\) is
\(br e^{-b\theta}/(de^\kappa+r e^{-b\theta})<m\) if \(m>0\), and the
mean decreases with tilt at fixed positive \(t\). For \(m=0\) the sign
is negative at every positive tilt.

Prescribe the same sufficiently negative \(x\) for two middle arguments
\(z,z'>\ell\). The right arguments differ by \((z-z')/\rho\).
Subtracting (12), with \(u=(z'+\kappa-\lambda x)/\rho\), gives

\[
|\rho[h(u+(z-z')/\rho)-h(u)]-h(z)+h(z')|\le2\eta
\]

for all sufficiently large \(u\). Fix once and for all \(N_j\to\infty\)
with \(h(N_j)/N_j\to c\in[0,H]\). Average from a sufficiently large
fixed lower bound to \(N_j\). For a shift \(s\) the integral of the
increment reduces to the difference of two oriented end integrals. The
upper one differs from \(s h(N_j)\) by at most \(Hs^2/2\). Hence for
\(g(x)=h(x)-cx\),

\[
|g(z)-g(z')|\le2\eta\quad(z,z'\ge\ell),\qquad |g(z)|\le2\eta\quad(z\ge\ell). \tag{13}
\]

We used continuity and \(g(0)=0\) with \(0\ge\ell\). The starting point
of averaging may depend on the pair, while the slope never does.

\textbf{Completing the estimate.} Put \(D_0=K-c\kappa\). If
\(\kappa\ge0\), let \(t\downarrow0\) and then \(\theta\downarrow0\).
Both outer arguments equal \(\log(de^\kappa+r)\ge0\) and \(z\ge\ell\),
so \(|D_0|\le3\eta\). At \(t=0\) increasing \(\theta\) sends \(x\) down
to \(-\infty\), with \(y\ge0,z\ge\ell\). These limits are allowed in the
restricted experiment as well.

For \(\kappa<0\) in the full experiment take \(t\uparrow d,\theta=0\),
giving \((x,z,y)=(0,-\kappa,0)\) and the same bound on \(D_0\). At
\(t=d\) increasing the tilt realizes \(\log(\lambda d)<x<0\), with
\(y\ge0,z\ge\ell\) since \(Z=dM_\theta+r e^{-b\theta}\ge d\). For
smaller \(x\) take a large positive tilt and vary \(t\) between zero and
\(d\). The left argument brackets the desired value, \(Z\ge de^\kappa\)
by affinity and the endpoint bounds, and \(y\ge0\) for sufficiently
large tilt. Continuity covers the junction.

For \(\lambda\ell\le\kappa<0\) on the restricted set necessarily
\(m>0\). Take \(t\downarrow0\) at fixed \(\theta>-\kappa/b\), then
decrease \(\theta\) to \(-\kappa/b\). The limiting triple is
\((\kappa/\lambda,0,0)\) and (13) controls all its entries. Increasing
the tilt at the limiting anchor covers every \(x<\ell\) with the other
two arguments still controlled. In all cases

\[
|g(z)-\rho g(y)|\le\lambda |g(z)|+\rho|g(z)-g(y)|\le2\eta,
\]

so (12) gives \(\lambda|g(x)|\le6\eta\). This proves the asserted
positive estimates.

\textbf{Comparison when both contrasts are known to vanish.} The
constant \(6/\lambda\) works across all benchmark contrasts. In the case
\(\kappa=K=0\), \cite[Lemma 2 and Theorem 5]{14} give a smaller
coefficient for the score error on upward tests,

\[
C_m=\begin{cases}
\max\{2,(1+2\rho)/\lambda\}, &m=0,\\
(3+2\rho)/\lambda, &m>0 .
\end{cases}
\]

Indeed (13) controls \(g\) by \(2\eta\) on \([\ell,\infty)\). For
\(m>0\) substitute a triple from §4.1 in (12) to get
\(\lambda |g(x)|\le(3+2\rho)\eta\). At \(m=0\) use the limiting triple
\(z=0\), \(\theta=-x/a\) for each negative \(x\), saving \(2\eta\)
because \(g(0)=0\). For equal spacings at the middle target the
coefficient drops from 12 to 4. These estimates do not assert
optimality.

\subsubsection{8.3 Two different failures below the
threshold}\label{two-different-failures-below-the-threshold}

\textbf{Positive target.} Suppose \(m>0\) and \(\kappa/\lambda<\ell\).
Choose \(\kappa/\lambda<u_-<u_+<\ell\). At \(t=0,\theta=-\kappa/b\) the
left argument is below \(u_-\) and the right above \(u_+\). Decrease the
tilt slightly to make the mean strictly greater than \(m\) while
preserving both inequalities. For all sufficiently small \(t\) the same
holds and \(\log(d-t)>u_+\). Every permitted tilt must be larger. By the
monotonicities in §5, all tests for some fixed small cutoff therefore
have \(x<u_-\) and \(y,z>u_+\). Take a smooth step \(\psi\) equal to one
below \(u_-\) and zero above \(u_+\). The score and contrast

\[
h(x)=x+(J/\lambda)\psi(x),\qquad K=\kappa+J
\]

give zero residual on every test. Small nonzero \(J\) keeps
\(1/2\le h'\le3/2\). Integrating \(h(\log u)\) produces a non-KL
generator with exactly the same unique choices.

\textbf{Middle target.} Now \(d=1\) and \(\kappa<0\). There is exact
identification at each fixed cutoff by §5. For failure of uniform
stability choose a fixed small nonzero \(J\) and set \(g=0\) on
\([0,\infty)\), \(g(x)=J(1-3v^2+2v^3)\) for \(\kappa\le x\le0\), where
\(v=(x-\kappa)/(-\kappa)\). Extend to the left by

\[
\lambda g(\kappa-a\theta)=J-\rho g(\kappa+b\theta)\quad(\theta>0).
\]

The derivatives match at the junctions and \(g=J/\lambda\) below
\(\kappa/\lambda\). Take \(h(x)=x+g(x)\) with slopes in \([1/2,3/2]\),
\(K=\kappa+J\). In (2), \(z=\log(1-t+tM_\theta e^{-\kappa})\ge0\). For
\(0\le\theta\le-\kappa/b\), \(z\le Te^{-\kappa/\lambda}\), so the
residual is at most \(\lVert g'\rVert_\infty Te^{-\kappa/\lambda}\) by
comparison with the extension identity. For larger tilts \(g(y)=0\) and
\(e^x\le e^{\kappa/\lambda}+T\), so the distance above the constant left
region is at most \(Te^{-\kappa/\lambda}\) if positive. The same bound
follows. Since \(\sum v_i^2/q_i=L'\) at \(m=0\), the log-odds error is
at most twice this bound. Only \(c=1\) gives a bounded global derivative
error, and that error is at least \(|J|\) for every \(T\). This finishes
the proof. \(\square\)

For the middle target and fixed \(\kappa<0\), \cite[Theorem 7.1(2)]{18}
also proves a matching upper bound. The best common coefficient of
\(H\xi\) for the two errors in (11) on \(\mathcal Q_{\kappa,T}\) is
finite at every positive cutoff and has order \(1/T\) as
\(T\downarrow0\). Thus the loss of uniformity has a specific rate.

\textbf{Which mean was used?} The restriction in Theorem 8.1 uses the
original mean. In §5 the mean is evaluated after multiplying the middle
weight by \(e^{-\kappa}\) and normalizing. For \(a=b=1\), \(m=1/4\) and
\(p=(0.2,0.4,0.4)\), the original mean is \(0.2\). Multiplying the
middle weight by \(1/4\) and normalizing gives mean \(2/7>1/4\). The
same reference changes sides for \(\kappa=\log 4\).

If an ordinary projection cutoff is used instead, define
\(\psi_\kappa(t)=G^{-1}(G(t)-\kappa)\). Then
\(\mathcal Q_{\kappa,T}=\mathcal Q_{0,\psi_\kappa(T)}\) as sets of
inputs. The benchmark in (12) is still the rewarded one. A
cutoff-independent bound transfers, while a numerical critical cutoff
must be transformed.

\subsubsection{8.4 A fixed cutoff can close a
gap}\label{a-fixed-cutoff-can-close-a-gap}

Here is a derivation of the exact transition in \cite[Proposition 7]{18}
for the smooth class above. Assume \(m>0\) and \(\kappa<\lambda\ell\).
At the original-mean boundary the reference is \(q(\psi_\kappa(t))\)
with \(\psi_\kappa(t)>t\). Set

\[
X(t)=\log(t/\psi_\kappa(t)),\qquad Y(t)=\log\frac{r+\rho t}{r+\rho\psi_\kappa(t)},\qquad
B(T)=\min\{\ell,\min_{0\le t\le T}Y(t)\}.
\]

Endpoint values are continuous limits. The elasticity
\(tG'(t)=\lambda+t/(d-t)+\rho^2t/(r+\rho t)\) increases strictly.
Differentiating \(G(\psi_\kappa(t))=G(t)-\kappa\) gives
\(t\psi_\kappa'(t)/\psi_\kappa(t)<1\). Thus \(X\) increases from
\(\kappa/\lambda\) to zero, the first limit following by removing
\(\lambda\log t\) from \(G\). Meanwhile \(B\) is continuous
nonincreasing with \(B(0)=\ell<0\). There is one crossing
\(X(T_c)=B(T_c)\).

For clarity, the mean restriction gives \(\theta>\theta_m(t)>0\), since
at zero tilt \(Z=1+(d-t)(e^\kappa-1)<1\) and the original mean is
\(m/Z>m\). As \(\theta\) increases the left argument decreases to
\(\log(\lambda t)\) and the right increases to infinity. Over the
connected test region their ranges are \((-\infty,X(T))\) and
\((\min_{[0,T]}Y,\infty)\) up to endpoints. The middle range is
\((\ell,\infty)\) because
\(Z/e^\kappa=d+r e^{-b\theta-\kappa}+t(M_\theta e^{-\kappa}-1)>d\) and
§8.2 supplies all larger values. Lemma 5.1 applies on this connected
open region by the same local proof, since the determinant never
vanishes. The middle and right formulas agree and cover
\((B(T),\infty)\). If \(T\ge T_c\) continuity identifies the left
intercept even at touching. If \(T<T_c\) a smooth step in the gap gives
exactly the counterexample of §8.3. This proves the exact criterion. For
quantitative estimates at the touching point see \cite[Theorem 7.1]{18}.

\textbf{Example (\cite[§2.4]{18}).} Let \(a=b=1\), \(m=4/5\) and
\(\kappa=G(3/100)-G(3/20)\). Since \(Y(t)\ge\log(8/9)>\ell\), the
boundary \(B(T)\) equals \(\log(1/5)\) throughout. Now
\(\psi_\kappa(3/100)=3/20\), giving \(X(3/100)=\log(1/5)\). Thus the
critical cutoff for the rewarded choice is \(0.03\), while the same
references have ordinary cutoff \(0.15\). Figure 2 shows how the gap
closes at the critical cutoff and the ranges overlap beyond it.

\begin{figure}[htbp]\begin{minipage}{\linewidth}
\centering \includegraphics{gap.png}\par\smallskip\raggedright\small \textbf{Figure 2.} For \(a=b=1\), \(m=4/5\) and
\(\kappa=G(3/100)-G(3/20)\), the unsampled interval \((X(T),B(T))\)
closes at \(T_c\). The two open ranges miss just their shared endpoint
there. Continuity fixes the value at that endpoint, so exact
identification includes equality.
\end{minipage}\end{figure}

\subsubsection{8.5 Units and
interpretation}\label{units-and-interpretation}

As in \cite[Theorem 5]{14}, the score estimate passes to both the
generator and the divergence. If \(E=\sup|h(x)-cx|<\infty\), integrating
between one and \(u\) shows

\[
|f(u)-cu\log u-(f'(1)-c)(u-1)|\le E|u-1|.
\]

Weighting and summing bounds the divergence error by
\(E\lVert q-p\rVert_1\). If \(h(1)>6\eta/\lambda\), (11) gives
\(c\ge h(1)-6\eta/\lambda>0\) and
\(|K/c-\kappa|\le3\eta/(h(1)-6\eta/\lambda)\). Here \(h(1)\) measures
the score change between ratios one and \(e\). The condition fixes a
positive scale relative to the noise. A small absolute bound alone does
not control division by an almost zero scale.

\subsection{9. When the instrument reports an objective
gap}\label{when-the-instrument-reports-an-objective-gap}

Let the benchmark and candidate contrasts vanish. Use ordinary upward
tests with \(t=t_*\) and put

\[
\Delta_p=F_p(t)-\inf_{0<s<d}F_p(s),\qquad D_p=F'_p(t),\qquad W(t)=t(d-t)/d .
\]

Retain \(0\le uf''(u)\le H\) and \(C^2\) regularity. Define
\(\mathcal E_c\) as the supremum over \(u\ne1\) of the absolute
generator difference in §8.5 divided by \(|u-1|\). For \(u<1\) the
average of \(|\log z|\) on \([u,1]\) is at most one, so this part is
bounded by \(H+|c|\). The large-ratio side decides finiteness.

\subsubsection{9.1 The price of a local
comparison}\label{the-price-of-a-local-comparison}

For \(0<s\le W(t)/2\) move by \(s\) against the sign of \(D_p\). Both
distances to the endpoints stay at least half their initial values.
Since \(F_p''\le H L'\), Taylor's inequality yields

\[
|D_p|\le\Delta_p/s+Hs/W(t). \tag{14}
\]

In particular, as in \cite[Proposition 6(1)]{14},
\(\Delta_p\le\eta^2W(t)/(4H)\) with \(0<\eta\le H\) implies
\(|D_p|\le\eta\) by taking \(s=\eta W(t)/(2H)\). A fixed absolute
tolerance does not give this conclusion near the endpoint. Even the unit
KL example makes this visible. With a centered slice and feasible prior
\(q(t)\), the cost at \(q(2t)\) is the binary divergence of \(2t\) from
\(t\). It tends to zero while the log-odds difference tends to
\(\log 2\). Replacing \(2t\) by \(\sqrt t\) gives a vanishing cost and
divergent log-odds difference, by direct expansion of the two
logarithms.

\subsubsection{9.2 A sharp threshold for finite
approximation}\label{a-sharp-threshold-for-finite-approximation}

\textbf{Theorem 9.1 (\cite{14}, Theorem 8, one-sided tests).} Fix
\(0<T\le d\), set \(K=\kappa=0\) and take a finite convex \(C^2\)
generator with \(f(1)=0\) and \(0\le uf''(u)\le H\) for \(u>0\),
\(H>0\). Suppose \(\Delta_p\le tR(t)\) on all upward tests with
\(0<t<T\), where \(R\) is finite nonnegative and \(R(t)=o(\log(e/t))\)
at zero. Then \(\mathcal E_c<\infty\) for some \(c\in[0,H]\). For any
\(\epsilon>0\) there is a smooth generator with curvature
\(1\le uf''(u)\le3/2\) and \(\Delta_p\le\epsilon t\log(e/t)\) for every
upward test, but \(\mathcal E_c=\infty\) for every \(c\).

\textbf{Proof.} We first derive the dilation limit of \cite[Lemma 7]{14}.
Fix one \(\bar t\in(0,T)\) and apply (14) at this anchor. The score is
uniformly bounded as the tilt varies. All \(z>0\) occur by continuity of
the normalizer and its divergence at infinity, and
\(\log(\lambda\bar t)<x<0\). Since \(y=(z-\lambda x)/\rho\), Lipschitz
continuity and boundedness of \(h(x)\) imply

\[
|\rho h(z/\rho)-h(z)|\le C\qquad(z\ge0).
\]

The successive differences of \(\rho^n h(v/\rho^n)\) are at most
\(C\rho^n\) in magnitude. The limit \(J(v)\) is \(H\)-Lipschitz,
nondecreasing, within \(C/(1-\rho)\) of \(h\) on the positive half-line,
and satisfies \(J(\rho v)=\rho J(v)\). One anchor yields discrete
scaling, leaving room for a periodic function of \(\log v\).

To force additivity take \(\xi_1,\xi_2>0\), \(N=\rho^{-n}\) and
\(x=-N\rho \xi_1/\lambda\). Use middle arguments \(z=N\rho \xi_2\) and
\(z=1\) with \(\theta=(z-x)/a\). In both cases

\[
t=e^x\,\frac{1-B_\theta e^{-z}}{\lambda+\rho e^{-(a+b)\theta}-e^{-a\theta}} .
\]

The fraction tends to a strictly positive finite limit. Hence
\(\log(e/t)=-x+O(1)\) and (14) with \(s=W(t)/2\) gives
\(|D_p|\le4R(t)+H/2=o(N)\) eventually. The two right arguments are
\(N(\xi_1+\xi_2)\) and \(N\xi_1+1/\rho\). Subtract the scores, divide by
\(N\) and pass to the limit. The common negative term cancels and
Lipschitz continuity disposes of the fixed shift. Thus

\[
\rho[J(\xi_1+\xi_2)-J(\xi_1)]=J(\rho \xi_2)=\rho J(\xi_2).
\]

Continuity gives \(J(v)=cv\). The bounded positive-axis derivative error
and the negative-axis integral estimate prove finiteness.

\textbf{Sharpness.} Let \(P=\log(1/\rho)\), and choose
\(\omega(v)=C_1+\sin(2\pi v/P)\) with \(C_1\) large enough that
\(\omega\) and \(\omega+\omega'\) are nonnegative. Use a smooth
nondecreasing cutoff \(\chi\) equal to zero up to \(1/2\) and one from
\(1\) onward. Set

\[
\Psi(v)=\chi(v)v\omega(\log v)\ (v>0),\quad \Psi(v)=0\ (v\le0),\qquad h(v)=v+\delta \Psi(v).
\]

Then \(0\le \Psi'\le C_2\) and \(0\le\rho \Psi(v/\rho)-\Psi(v)\le C_3\)
by periodicity and the cutoff. Integrate \(h(\log u)\) from one, taking
\(0<\delta C_2\le1/2\). At an ordinary test \(x<0\),
\(y=(z-\lambda x)/\rho\), so

\[
0\le D_p=\delta[\rho \Psi(y)-\Psi(z)]\le\delta(C_3+C_2\lambda|x|).
\]

The supporting line gives \(\Delta_p\le tD_p\), and \(e^x\ge\lambda t\)
gives the required gap for sufficiently small \(\delta\). By integration
by parts \(e^{-v}f(e^v)=h(v)+O(1)\) as \(v\to\infty\) because \(h'\) is
bounded. For any \(c\) choose a phase \(s\) with
\(1+\delta\omega(s)\ne c\). Along \(v_n=\exp(s+nP)\) the difference
\(h(v_n)-cv_n\) is unbounded in magnitude. Here \(f'(1)=0\), so the
affine term in the approximating generator is \(-c(u-1)\). No affine
correction can absorb this after division by \(e^{v_n}-1\). \(\square\)

The conclusion concerns finiteness for one objective. It does not
estimate a rate tending to zero uniformly over a sequence of objectives.
Nor does it bound \(h(x)-cx\) on the negative half-line. These
distinctions explain why the sharp threshold differs from the local
tolerance in §9.1.

\subsubsection{9.3 Why both directions change the
threshold}\label{why-both-directions-change-the-threshold}

\textbf{Theorem 9.2 (\cite{14}, Theorem 9, two-sided tests).} Suppose
\(K=\kappa=0\) and \(f\) is finite, convex and \(C^2\) on \((0,\infty)\)
with \(f(1)=0\) and \(0\le uf''(u)\le H\) for \(H>0\). Put
\(P=\log(1/\rho)\) and \(Q=\log(1/\lambda)\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(P/Q\) is irrational, fix any \(\bar t\in(0,d)\). A uniform finite
  bound on \(\Delta_p\) for \(p=T_g q(\bar t)\) over all
  \(g\in\mathbb R\) implies \(\mathcal E_c<\infty\) for some
  \(c\in[0,H]\).
\item
  If \(P/Q\) is rational, for each \(\epsilon>0\) there exists a smooth
  normalized generator with \(1\le uf''(u)\le3/2\) and
  \(\Delta_p\le\epsilon\) for every positive prior, yet
  \(\mathcal E_c=\infty\) for every \(c\).
\end{enumerate}

\textbf{Proof.} For the first assertion the first part of the proof of
Theorem 9.1 used only a bounded gap at the fixed anchor for
\(\theta>0\). It produced a continuous \(J\) with
\(J(\rho v)=\rho J(v)\) and bounded \(h-J\) on \([0,\infty)\). For
\(\theta<0\) the right log ratio satisfies
\(\log(r+\rho\bar t)\le y<0\). The middle argument \(z\) runs through
all positive values since the log normalizer starts at zero and tends to
infinity. The bounded score from (14), the identity
\(x=(z-\rho y)/\lambda\) and Lipschitz continuity give

\[
|\lambda h(z/\lambda)-h(z)|\le C'\qquad(z\ge0).
\]

Substitute \(z=v/\rho^n\), multiply by \(\rho^n\) and pass to the limit.
Hence \(J(\lambda v)=\lambda J(v)\). The continuous function
\(u\mapsto e^{-u}J(e^u)\) has periods \(P,Q\). Density of their integer
span forces constancy. Thus \(J(v)=cv\) for \(0\le c\le H\), and the
integration bound of §9 gives the claim.

For the second assertion choose a positive common unit of which both
\(P\) and \(Q\) are integer multiples. Use it as the period of
\(\omega\) in the sharpness construction of §9.2. For either
\(w=\lambda\) or \(w=\rho\) the cutoff then gives
\(0\le w\Psi(v/w)-\Psi(v)\le C_*\) for a common finite \(C_*\). For
\(\theta<0\) we have \(y<0\), \(x=(z+\rho|y|)/\lambda\) and
\(e^y\ge r+\rho t\ge\rho t\). Thus

\[
0\le D_p=\delta[\lambda\Psi(x)-\Psi(z)]
\le\delta\left(C_*+\rho C_2\log\frac1{\rho t}\right).
\]

For \(\theta>0\) the bound in §9.2 applies, and at zero tilt the gap
vanishes. Since \(\Delta_p\le tD_p\) in these cases and
\(t\log(e/t)\le1\), one small positive \(\delta\) gives the desired
uniform tolerance and curvature bounds. The nonconstant periodic factor
still makes \(\mathcal E_c\) infinite by the phase argument of §9.2.
\(\square\)

\textbf{Equal spacings.} If \(a=b\) then \(\lambda=\rho=1/2\) and
\(P/Q=1\). Even in the symmetric experiment of §4.2, no strictly
positive uniform gap tolerance alone guarantees finite \(\mathcal E_c\),
however small the tolerance. Exact agreement still identifies KL. The
arithmetic in Theorem 9.2 concerns logarithms of weights, whereas §6
uses the ratio of site spacings.

\subsection{10. Local changes far along a tilt
orbit}\label{local-changes-far-along-a-tilt-orbit}

\subsubsection{10.1 What is observed}\label{what-is-observed}

For an exact solver \(R\) without reward write \(R(T_uq(t))=q(w_t(u))\)
and \(g_t(u)=L(w_t(u))\).

\textbf{Theorem 10.1 (\cite{19}, Theorem 3).} Let \(R\) select the exact
minimum at each positive prior with zero reward. For a twice
continuously differentiable generator with \(0<\mu\le uf''(u)\le H\) put

\[
\Omega(U)=\sup_{0<t<d}\ \sup_{\theta,\theta'\in[U,U+1]}
|g_t(-\theta)-g_t(-\theta')|.
\]

Then \(\Omega(U)\to0\) if and only if for a common \(c\in[\mu,H]\) both
conditions hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  On \(z\ge d\), \(f(z)=cz\log z+(f'(1)-c)(z-1)\).
\item
  At zero, \(\exp(f'(z))\) is regularly varying with index \(c\).
  Equivalently its ratio at \(sz\) and \(z\) tends to \(s^c\) for every
  fixed \(s>0\).
\end{enumerate}

For the second condition the residual \(\varphi(x)=f'(e^x)-f'(1)-cx\)
has vanishing oscillation over unit-length intervals far to the left. A
slowly drifting residual need not converge. For a \(C^1\) residual
illustrating \cite[Corollary 3.1(2)]{19}, let
\(\varphi(x)=\epsilon\log(1+(\log d-x)^2)\) for \(x<\log d\) and zero
otherwise. This is continuously differentiable with
\(|\varphi'|\le\epsilon\) and \(\varphi'(x)\to0\) at negative infinity.
For \(0<\epsilon<c\), integrating \(f'(z)=c\log z+\varphi(\log z)\) from
one gives \(f(1)=0\), positive bounded log-scale curvature and both
conditions. The residual diverges as \(x\to-\infty\). The example
separates the tail test from exact global characterization.

We use regular variation in the sense of \cite{BGT} at the zero endpoint.
As in §8, \(h(x)=f'(e^x)-f'(1)\) and \(\varphi(x)=h(x)-cx\). In
particular \(\varphi\) is Lipschitz. The second condition is equivalent
to

\[
V(X)=\sup_{x,x'\le-X,\ |x-x'|\le1}|\varphi(x')-\varphi(x)|\longrightarrow0. \tag{15}
\]

Indeed taking logarithms converts the ratio test to convergence of each
fixed increment with shift \(\log s\). A finite mesh in \([-1,0]\) and
the uniform Lipschitz bound give uniform convergence in that interval.
Conversely subdivide any fixed shift into finitely many increments of
length at most one.

The position of the supremum over \(t\) is essential. A fixed anchor has
a positive lower bound \(\lambda t\) for its left ratio. To see the
entire tail, the anchor must be allowed to approach zero as the tilt
goes to infinity.

\subsubsection{10.2 A bound for the implicit
solution}\label{a-bound-for-the-implicit-solution}

\textbf{Proof of Theorem 10.1.} Write
\(Y_i(\theta)=\log(q_i(t)/(T_{-\theta}q(t))_i)\), so
\(Y_0=\log(B_\theta+t(M_\theta-1))\), \(Y_-=Y_0-a\theta\),
\(Y_+=Y_0+b\theta\). For \(w=L^{-1}(y)\) put

\[
S_t(y,\theta)=\sum_i v_i h\left(Y_i(\theta)+\log\frac{q_i(w)}{q_i(t)}\right).
\]

The fitted coordinate is the unique root \(g_t(-\theta)\). Section 8
gives \(\mu\lambda\le\partial_y S_t\le H\). Also \(|Y_i'|\le a+b\) by
differentiation of the normalizer. Consequently
\(|\partial_\theta S_t|\le2H(a+b)\) and the fitted log odds are
Lipschitz in tilt uniformly in the anchor. At zero tilt the fit is the
anchor by strict Jensen. Define \(E_t(\theta)=g_t(-\theta)-L(t)\).

Assume first \(\Omega(U)\to0\). Summing successive unit oscillations and
taking Cesàro means gives \(\sup_t|E_t(\theta)|=o(\theta)\). Covering
any bounded shift by a bounded number of unit intervals gives, for every
fixed \(D>0\),

\[
\sup_{t,\ |s|\le D}|E_t(\theta+s)-E_t(\theta)|=o(1). \tag{16}
\]

These are distinct conclusions. The first alone would admit bounded but
persistently periodic errors.

\subsubsection{10.3 Two limits at the small-mass
endpoint}\label{two-limits-at-the-small-mass-endpoint}

Put \(k_\theta=\log B_\theta\), \(\chi=\mathbf1_{\{m=0\}}\) and define

\[
J_\theta(z,\delta)=
\lambda h(z-a\theta+\delta)+\rho h(z+b\theta+\chi\delta)-h(z).
\]

Let \(\delta_0(\theta)\) be its unique zero in \(\delta\) at
\(z=k_\theta\). The slope in \(\delta\) is at least \(\lambda\mu\), so
the root exists and varies continuously. For \(w=L^{-1}(L(t)+\delta)\)
we have exactly

\[
\frac wt=\frac{de^\delta}{d-t+te^\delta},\qquad
\frac{d-w}{d-t}=\frac d{d-t+te^\delta}.
\]

Whenever \(t\to0\) and \(te^\delta\to0\), the three log corrections
therefore equal \((\delta,0,\chi\delta)+o(1)\), including the right
correction since \(r>0\) or \(q_+\) is proportional to \(t\). At fixed
\(\theta\) the uniform Lipschitz estimate bounds \(E_t(\theta)\).
Substitution into the score, followed by the lower slope bound, gives
\(E_t(\theta)\to\delta_0(\theta)\) as \(t\downarrow0\). The bounds above
pass to \(\delta_0\) by taking the limit for each pair of arguments.
Thus \(\delta_0=o(\theta)\) and it has vanishing increments on bounded
shifts.

For a fixed \(z>\ell\) take \(t_\theta=(e^z-d)e^{-a\theta}/\lambda\),
and for \(z=\ell\) take \(t_\theta=e^{-2a\theta}\). Then
\(Y_0(\theta)\to z\). We need the stronger conclusion

\[
E_{t_\theta}(\theta)-\delta_0(\theta)\to0. \tag{17}
\]

It cannot be deduced by interchanging the two limits above. Keep the
anchor \(t_\theta\) and step back to \(\theta'=\theta-s\) for fixed
\(s>0\). Since \(M_{\theta'}-1\le\lambda e^{a\theta'}\),

\[
0\le Y_0(\theta')-k_{\theta'}\le C_z e^{-as}
\]

with \(C_z\) independent of \(s\) for large \(\theta\). Uniform
sublinear growth gives \(t_\theta\exp E_{t_\theta}(\theta')\to0\).
Replacing the log corrections as above costs \(o(1)\) in the score, and
replacing \(Y_0\) by \(k_{\theta'}\) costs at most \(2HC_z e^{-as}\).
The deviation from the endpoint root at \(\theta'\) is therefore at most
this sum divided by \(\lambda\mu\). Use (16) for the fit and the
endpoint root to return to \(\theta\). First take the upper limit in
\(\theta\) and then let \(s\to\infty\). This proves (17).

\subsubsection{10.4 Averaging eliminates the two
translations}\label{averaging-eliminates-the-two-translations}

Write \(P_-=-a\theta+\delta_0(\theta)\) and
\(P_+=b\theta+\chi\delta_0(\theta)\). At the moving anchor (17) gives,
for each fixed \(z\ge\ell\),

\[
h(z)=\lambda h(z+P_-)+\rho h(z+P_+)+o(1).
\]

Subtract this equation at \(\ell\). For either translation \(P\) with
linear coefficient \(k=-a\) or \(b\), put \(s=(z-\ell)/k\) and
\(A(\theta)=h(\ell+P(\theta))\). Equation (16) for \(\delta_0\) turns
the corresponding difference into \(A(\theta+s)-A(\theta)+o(1)\).
Integrate from a fixed sufficiently large \(N_0\) to \(N\). The integral
of the increment is

\[
\int_N^{N+s} A(v)\,dv-\int_{N_0}^{N_0+s} A(v)\,dv=s h(kN)+o(N),
\]

also for negative \(s\), by sublinear growth and Lipschitz continuity.
Division by \(N\) yields

\[
h(z)-h(\ell)=(z-\ell)\left[\lambda\frac{h(-aN)}{-aN}+
\rho\frac{h(bN)}{bN}\right]+o(1).
\]

Taking \(z=\ell+1\) proves convergence of the bracket to some
\(c\in[\mu,H]\). The same sequence works for all \(z\) and \(h(0)=0\).
Thus \(\varphi=0\) on \([\ell,\infty)\), giving the first condition upon
integration.

For large \(\theta\) the middle and right endpoint arguments lie in this
half-line. The endpoint equation reduces to

\[
c(\lambda+\rho\chi)\delta_0(\theta)=-\lambda\varphi(k_\theta-a\theta+\delta_0(\theta)). \tag{18}
\]

The argument on the right is continuous and tends to \(-\infty\), hence
takes every sufficiently negative value \(x\). Any such preimage tends
to infinity as \(x\to-\infty\). For \(x-1\le x'\le x\) increase
\(\theta\) by \((x-x')/a\). The argument becomes \(x'+o(1)\) uniformly
by (16) and convergence of \(k_\theta\). Equation (18) at the two points
and Lipschitz continuity prove (15).

\subsubsection{10.5 Sufficiency uniformly over all
anchors}\label{sufficiency-uniformly-over-all-anchors}

Assume the two conditions. Telescoping increments bounded by \(V(X)\) to
the left of \(-X\) gives \(\varphi(x)=o(|x|)\) at negative infinity, by
dividing by \(|x|\) before sending \(X\) to infinity. At \(w=t\) the
score is \(\lambda\varphi(Y_-)\), because \(Y_0,Y_+\ge\ell\) and
\(v\cdot Y=0\). The lower slope implies

\[
|E_t(\theta)|\le\mu^{-1}\max_{\ell-a\theta\le x\le0}|\varphi(x)|=o(\theta)
\]

uniformly. Keep the fitted \(w\) at \(\theta\) fixed while increasing
the tilt magnitude by \(s\in[0,1]\). Each log correction has magnitude
at most \(|E_t(\theta)|\), since the derivatives of
\(\log q_i(L^{-1}(y))\) have magnitude at most one. The linear part of
the score is constant during this move and the right residual vanishes
eventually, as \(Y_+\ge\ell+b\theta\).

Split the anchors at \(p_\theta=e^{-a\theta/2}\). For \(t\ge p_\theta\)
the middle argument is at least \(\log\lambda+a\theta/2-o(\theta)\), so
its residual vanishes. The left exponential \(e^{Y_-}\) stays above
\(\lambda t\) and decreases by at most \(e^{-a\theta}\) using §4.1. The
change of its logarithm is at most \(p_\theta/\lambda\), and the fixed
correction cancels.

For \(t<p_\theta\), take \(\theta\) so large that
\(|E_t(\theta)|\le a\theta/8\). The explicit odds formula gives
\(w\le2e^{-3a\theta/8}\). Hence the middle correction has magnitude at
most \(2(w+t)/d=o(1)\) uniformly. Since \(Y_0\ge\ell\), the middle
residual is uniformly small. The left exponential is at most
\(\lambda t+e^{-a\theta}\le2p_\theta\). Even after correction the log
argument is below \(-a\theta/4\) for large \(\theta\) and changes by at
most \(a+b\). Its residual change is bounded by
\(\lceil a+b\rceil V(a\theta/4)\).

In either case the changed score at the old fit is \(o(1)\) uniformly.
Dividing by \(\mu\lambda\) bounds the change of fitted log odds. Start
at the smaller of any two arguments in \([U,U+1]\) to conclude
\(\Omega(U)\to0\). \(\square\)

\subsubsection{10.6 What the limit does not
control}\label{what-the-limit-does-not-control}

For the logarithmically drifting example following the theorem, (18)
implies \(\delta_0(\theta)\to-\infty\). Fixed-tilt convergence to that
endpoint root then gives unbounded absolute errors over the family. Yet
on every fixed anchor the left ratio stays above \(\lambda t\), so the
anchor-score bound controls the error on the entire negative orbit. This
explains why a simulation using a fixed grid bounded away from zero can
miss the distinction.

Conversely, following \cite[Proposition 4]{19}, take
\(h(x)=x+\epsilon\psi(x)\) for a nonzero smooth bump supported inside
\((0,\infty)\) and choose \(\epsilon>0\) with
\(\epsilon\lVert \psi'\rVert_\infty<1\). The score at the anchor is
bounded by \(2\epsilon\lVert \psi\rVert_\infty\), hence all fitted
errors are bounded. Half-line agreement fails and Theorem 10.1 excludes
vanishing oscillation. Bounded accumulated error and small distant
increments are logically independent.

The direction is also essential. For \(m>0\), \cite[Proposition 4]{19}
shows that the same bump admits a common integrable bound on
\(|g_t'(u)|\) for \(u\ge0\). Indeed the right prior mass under
\(T_u q(t)\) tends to one uniformly since \(q_+(t)\ge r>0\). At the
fitted law the right ratio is at most \((r+\rho d)/(T_u q(t))_+\),
eventually less than one. The other two log ratios at the anchor tend
uniformly to positive infinity because the normalizer is at least
\(re^{bu}\). The bounded log-odds error changes each argument by only a
bounded amount. Thus eventually all fitted arguments miss the positive
compact support of the bump, so the score reduces to KL and \(g_t\) is
constant there. On the remaining compact interval §10.2 supplies a
uniform derivative bound. This positive-side behavior coexists with
nonvanishing negative-side oscillation.

\subsection{11. Finite records and what an estimator can
know}\label{finite-records-and-what-an-estimator-can-know}

\subsubsection{11.1 An exact interpolation
problem}\label{an-exact-interpolation-problem}

The infinite tests above reach unbounded arguments. A finite data set
naturally leads to partial identification. We now work with continuously
differentiable generators and global secant bounds on \(h\), allowing
changes of slope at knots. The formulation is related to \cite[§3]{18},
which fits a normalized spline by residual minimization. Here the
question is the set of all exact extensions.

Take reference laws \(p^{(j)}\), observed choices \(q(t_j)\) and a
common unknown contrast \(K\), and \(0<t_j<d\). Form the numbers

\[
x_{ij}=\log(q_i(t_j)/p_i^{(j)}).
\]

Let \(z_1<\cdots<z_N\) be the distinct observed log ratios together with
zero. Write \(y_k=f'(e^{z_k})-f'(1)\) and let \(k(i,j)\) locate the
observed ratio in the ordered list. The common score gives the following
linear constraints.

\[
\sum_i v_i y_{k(i,j)}=K,\qquad y_{k_0}=0,\qquad z_{k_0}=0.
\]

For a nondecreasing log-scale derivative whose slopes lie between
\(\mu>0\) and \(H\), add

\[
\mu(z_{k+1}-z_k)\le y_{k+1}-y_k\le H(z_{k+1}-z_k).
\]

\textbf{Proposition 11.1.} Feasibility is necessary and sufficient for
exact rationalization by a continuously differentiable generator whose
log-scale derivative obeys these secant bounds globally. Here the bounds
are required for every pair of distinct log arguments and the contrast
is common to all observations.

\textbf{Proof.} Necessity follows by stationarity and the secant
inequalities. For sufficiency interpolate the \(y_k\) linearly, and
continue on the two outer rays with slopes in \([\mu,H]\). Denote the
result by \(h\). Integrating \(h(\log z)\) from one to the argument
constructs \(f\) with \(f(1)=f'(1)=0\). Its derivative is strictly
increasing. Choose rewards \((0,-K,0)\), whose contrast equals \(K\).
The linear equations give stationarity of all observed choices and
strict convexity gives uniqueness. At zero the generator extends by a
finite limit because \(|\log z|\) is integrable there. \(\square\)

At knots the constructed generator need not be twice differentiable.
Thus these constraints characterize the stated secant class without
imposing a stronger smoothness assumption. A prescribed value of \(K\)
can be added as one equality. A prescribed value of \(h(z)\) at a chosen
point can be tested by inserting that point as an extra knot.

\subsubsection{11.2 Reading an error bar from a
gap}\label{reading-an-error-bar-from-a-gap}

Suppose adjacent knots are distance \(\Delta\) apart and the secant
slope is \((\mu+H)/2\). One interpolant uses slope \(H\) on the first
half and \(\mu\) on the second. Another uses them in the opposite order.
Both match the endpoints. At the midpoint the two scores differ by
\((H-\mu)\Delta/2\). If these are consecutive knots, both generators
rationalize the same observations. Any estimator of the midpoint score
then has worst-case error at least \((H-\mu)\Delta/4\) over these two
possibilities.

This is a local design bound conditional on the feasible endpoint
values. It does not assert that every design permits that particular
secant slope. It does explain why adding references can help most when
it fills long gaps in the log ratios actually visited, even if the new
reference lies quite near an old one in the probability simplex.

\subsubsection{11.3 Exact envelopes at arbitrary
locations}\label{exact-envelopes-at-arbitrary-locations}

For fixed adjacent heights \(A,B\) at \(x_0,x_0+\Delta\), the full
identified interval at \(x_0+s\), \(0\le s\le\Delta\), has endpoints

\[
\begin{aligned}
l(s)&=\max\{A+\mu s,\ B-H(\Delta-s)\},\\
u(s)&=\min\{A+Hs,\ B-\mu(\Delta-s)\}.
\end{aligned}\tag{19}
\]

Each bound follows by taking a secant from one endpoint. Conversely a
value between them gives two valid adjacent secants, so Proposition 11.1
constructs a global interpolant. This proves attainability even when the
observations couple this interval to distant knots. It assumes the
specified endpoint heights are jointly feasible.

Write \(D=B-A-\mu\Delta\) and \(R=H-\mu\). Subtracting \(A+\mu s\) gives
the interval \([\max(0,D-R(\Delta-s)),\min(Rs,D)]\). Its width is

\[
\min\{Rs,R(\Delta-s),D,R\Delta-D\}.
\]

It is largest at the midpoint and can vanish even over a long interval
if the secant slope equals \(\mu\) or \(H\). With absolute loss the
center of any identified interval is minimax at that point, because no
prediction lies within less than half the diameter of both extremes.
This decision statement is pointwise. Simultaneously chosen centers for
many different linear functionals need not arise from one feasible
vector.

When heights are unknown one inserts the new knot and minimizes and
maximizes its height over the same polytope. Every height is bounded by
\(H|z_k|\) and, with at least one record, the score equation bounds
\(K\). Thus a nonempty feasible polytope is compact and both extrema are
attained. Projecting onto the \(K\) coordinate gives a contrast interval
by the same argument.

\subsubsection{11.4 A design that separates contrast uncertainty from
interpolation
uncertainty}\label{a-design-that-separates-contrast-uncertainty-from-interpolation-uncertainty}

Take the symmetric target zero, observe first a feasible reference with
choice equal to that reference, and normalize \(h(0)=0\). Then \(K=0\).
Next take anchor \((1/4,1/2,1/4)\) and upward tilt \(\theta=\log 2\).
The reference is \((4/9,4/9,1/9)\) because \(Z=9/8\). Its three log
ratios are

\[
x=\log(9/16),\qquad z=\log(9/8),\qquad y=\log(9/4).
\]

The second observation imposes \(h(x)+h(y)=2h(z)\). For
\(\mu=1/2,H=3/2\) the heights \(h(s)=s\) are feasible. In fact the
slopes of the chords on \([x,z]\) and \([z,y]\) must agree since both
lengths equal \(\log2\). But zero is an extra knot inside the first
interval. Only the second interval is free of interior knots.
Conditional on the displayed identity heights, the two opposing slope
arrangements on \([z,y]\) yield midpoint uncertainty of width
\((\log2)/2\). Both keep \(K=0\). Even learning the precise contrast
leaves this uncertainty in the shape.

If instead the heights are allowed to vary, the whole family \(h(s)=cs\)
with \(1/2\le c\le3/2\) passes these records. A scale measurement is
therefore valuable even for a compact target interval. One can fix
\(h(1)\) when a normalization is desired, but this supplies a unit
convention unless it is tied to an external measurement.

\subsubsection{11.5 Deterministic noise and an exact interval
test}\label{deterministic-noise-and-an-exact-interval-test}

Suppose observation \(j\) only establishes
\(t_j\in[l_j,u_j]\subset(0,d)\), with priors and the target known
exactly. A common shortcut is to evaluate residuals at point estimates.
There is also an exact feasibility test that avoids this choice. Let

\[
S_j(t)=\sum_i v_i h(\log(q_i(t)/p_i^{(j)})).
\]

\textbf{Proposition 11.2.} Under the secant restrictions of Proposition
11.1 a fit exists within every reported interval if and only if the knot
system using the endpoint arguments and zero is feasible with

\[
S_j(l_j)\le K\le S_j(u_j)\quad\text{for each }j
\]

in place of the score equalities.

\textbf{Proof.} For \(s<t\), apply the lower secant bound to each
argument in its direction of motion. Multiplication by the corresponding
\(v_i\) makes all changes nonnegative. Their sum is at least
\(\mu(G(t)-G(s))>0\). Thus necessity follows by bracketing each root.
Conversely interpolate one common score as before. Each \(S_j\) is
continuous and strictly increasing, so it crosses \(K\) exactly once
within the interval. The resulting interior stationary point is the
unique minimizer. \(\square\)

A log-odds error budget \(\xi_j\) around \(\widehat t_j\) gives
\(l_j,u_j=L^{-1}(L(\widehat t_j)\mp\xi_j)\) with the minus sign for the
lower endpoint. For ordinary probability errors one can use the measured
middle coordinate \(q_0=d-t\) directly if the resulting bounds stay
interior. Clipping a lower endpoint to zero needs a separate limit
convention for log ratios.

For example, suppose \(n_j\) independent draws at each of \(J\)
references measure the middle indicator. Hoeffding's inequality
\cite{Hoe} and a union bound give simultaneous half-widths
\(\sqrt{\log(2J/\alpha)/(2n_j)}\) at coverage at least \(1-\alpha\),
\(0<\alpha<1\). No independence between references is needed for this
union bound. Intersect with the known feasible range. A vacuous lower
bound at zero can be dropped since the score tends to \(-\infty\), and
likewise a vacuous upper bound at \(d\) since the score tends to
\(+\infty\). An interval containing no feasible interior point rejects
the model on that record. The feasible parameter projection has at least
the stated coverage under correct specification. This construction gives
no claim of efficient inference and can be conservative near rare
events.

\subsubsection{11.6 A residual bound for a fixed spline
basis}\label{a-residual-bound-for-a-fixed-spline-basis}

We now use point estimates of the choices. The following normalized
formulation of \cite[Theorem 8]{18} makes the scale and the role of
convexity explicit. Here the true generator \(f\) is continuously
differentiable and its score \(h\) is nondecreasing and \(H\)-Lipschitz.
Each \(t_j\) is an interior optimum for a common contrast \(K\), and all
estimates \(\widetilde t_j\) lie in \((0,d)\). Unlike the uniqueness
argument in §11.5, the residual estimate permits a zero lower slope.
Assume \(S=h(1)>0\) and put \((\bar h,\bar K,\bar H)=(h,K,H)/S\). Thus
\(\bar h(0)=0\) and \(\bar h(1)=1\). Work on a compact log interval
containing the two normalization points \(0\) and \(1\) and every true
and estimated argument. Use linear splines with nodal basis \(\phi_k\)
and fixed knots including 0 and 1. Fix the corresponding heights at 0
and 1 and constrain all slopes to \([0,\bar H]\), using a valid
normalized upper bound. The feasible set of heights \(\omega\) is convex
and compact when nonempty. The fitted contrast \(\beta\) is
unrestricted.

For \(n\) records let \(\widetilde t_j\) estimate the true interior
choice \(t_j\), set \(x_{ij}(w)=\log(q_i(w)/p_i^{(j)})\), and define

\[
\begin{aligned}
A_{j,:}&=n^{-1/2}\left(\left(\sum_i v_i \phi_k(x_{ij}(\widetilde t_j))\right)_k,-1\right),\\
e_j&=|L(\widetilde t_j)-L(t_j)|,\qquad
\varepsilon=\left(n^{-1}\sum_j e_j^2\right)^{1/2}.
\end{aligned}
\]

Let \(\widehat\vartheta\) minimize \(\lVert A\vartheta\rVert_2^2\) over
these feasible \(\vartheta=(\omega,\beta)\). Eliminating \(\beta\) by
averaging the fitted scores leaves a continuous function of the heights,
so a minimizer exists. Suppose feasible heights \(\omega_0\) approximate
\(\bar h\) uniformly within \(\zeta\) and set
\(\vartheta_0=(\omega_0,\bar K)\). Moving the true normalized score from
\(t_j\) to \(\widetilde t_j\) costs at most \(\bar H e_j\) by the upper
secant estimate. Indeed, with
\(\bar S_j(w)=\sum_i v_i\bar h(x_{ij}(w))\), monotonicity and the sign
of each coordinate change give, for \(s<t\),

\[
0\le\bar S_j(t)-\bar S_j(s)
\le\bar H\sum_i v_i\log\frac{q_i(t)}{q_i(s)}
=\bar H[G(t)-G(s)]\le\bar H[L(t)-L(s)].
\]

The last step uses \(G'\le L'\) from §8.1 and requires no second
derivative of \(f\). Replacing the score function by the spline costs at
most \(2\zeta\) because \(\lVert v\rVert_1=2\). Taking root mean squares
yields \(\lVert A\vartheta_0\rVert_2\le2\zeta+\bar H\varepsilon\).

Convexity allows a sharper comparison than a triangle inequality between
the two residuals. The derivative at zero along the feasible segment
from \(\widehat\vartheta\) to \(\vartheta_0\) gives

\[
\langle A\widehat\vartheta,A(\vartheta_0-\widehat\vartheta)\rangle\ge0 .
\]

Expanding the squared norm of their sum therefore gives

\[
\lVert A(\widehat\vartheta-\vartheta_0)\rVert_2^2
\le\lVert A\vartheta_0\rVert_2^2-\lVert A\widehat\vartheta\rVert_2^2
\le\lVert A\vartheta_0\rVert_2^2 .
\]

Let \(\sigma\) be the infimum of \(\lVert A\chi\rVert_2\) over unit
vectors \(\chi\) vanishing at both fixed height coordinates. Since the
parameter difference lies in that subspace, for \(\sigma>0\) we obtain

\[
\lVert \widehat\vartheta-\vartheta_0\rVert_2
\le\frac{\lVert A\vartheta_0\rVert_2}{\sigma}
\le\frac{2\zeta+\bar H\varepsilon}{\sigma}.
\]

The factor two multiplying \(\zeta\) comes from the absolute score
weights. There is no additional factor from least squares. For a fixed
scale, \(\sigma\) is the least singular value on the free columns, taken
as zero if column rank fails. Finer knots can reduce \(\zeta\) while
destroying that rank. Even a well-conditioned fit leaves the
interpolation uncertainty in (19) when one returns to the full secant
class.

\subsection{12. Constrained calibration and ordinary policy
inversion}\label{constrained-calibration-and-ordinary-policy-inversion}

\subsubsection{12.1 When a static experiment survives
feedback}\label{when-a-static-experiment-survives-feedback}

Throughout this section \(0<\gamma<1\) unless an environment-specific
discount is displayed. In regularized control the effective reward
includes \(\gamma\) times a continuation value. In the recurrent example
in \cite[§5]{20} immediate rewards vanish, the outer actions terminate
and the middle action returns to the same state. Thus
\(u=(0,\gamma V_p,0)\) and \(K=-\gamma V_p\). A change of prior can
change the contrast, invalidating an experiment that assumes it is
fixed.

When the effective contrast stays fixed as the prior varies, Theorem 5.2
applies directly. In particular, suppose \(m>0\), the two spacings
differ, \(f\) is differentiable at one, or the contrast is known to
vanish. Under any of these alternatives, unique agreement with the
ordinary KL projection for every positive prior is equivalent to \(K=0\)
and a positive multiple of KL \cite[Theorem 1]{20}. Each alternative
rules out a positive hinge, and uniqueness excludes zero scale.

More generally let \(P_i\) be the next-state law for action \(i\). The
continuation contribution to the contrast is

\[
\gamma(\lambda P_- -P_0+\rho P_+)V.
\]

It vanishes for every bounded value function exactly when
\(P_0=\lambda P_-+\rho P_+\). Sufficiency follows by linearity. For
necessity test indicator functions. This elementary balance condition
permits action-dependent transitions while protecting the contrast from
arbitrary changes of the common value function. It need not be necessary
for the smaller set of value functions attained in a specified model.

Define the signed measure \(D_P=\lambda P_--P_0+\rho P_+\) and write
\(\operatorname{sp}(V)=\sup V-\inf V\). For a zero-mass signed measure
use \(\lVert D_P\rVert_{\rm TV}=\sup_A |D_P(A)|\). Its positive and
negative masses both equal this number. Subtracting \(\inf V\) and
integrating the two parts gives

\[
|D_P V|\le\lVert D_P\rVert_{\rm TV}\operatorname{sp}(V).
\]

Thus between two experiments at fixed transitions the unwanted contrast
change is at most
\(\gamma\lVert D_P\rVert_{\rm TV}\operatorname{sp}(V'-V)\). This
supplies the error budget in §5.3. In finite state spaces a
model-specific alternative is to compute the subspace spanned by
attainable differences \(V'-V\). Constancy over the experiment is
equivalent to \(D_P\) annihilating that subspace, by linearity. Balance
is necessary if those differences span all vectors modulo constants and
\(\gamma>0\).

For a concrete balanced example take two successor states, let the outer
actions lead deterministically to opposite states and use probabilities
\((\lambda,\rho)\) in the middle. The continuation reward can vary
across actions and still has zero contrast. If the middle probabilities
change to \((\lambda+\epsilon,\rho-\epsilon)\) within the simplex, the
contrast shift across two trials is exactly
\(\gamma\epsilon(\Delta V_2-\Delta V_1)\). Thus the preceding span bound
can be attained.

\subsubsection{12.2 A recurrent experiment in which even KL
fails}\label{a-recurrent-experiment-in-which-even-kl-fails}

At the recurrent state described above take \(s=(-1,0,1)\) and \(m=0\).
Write \(t\) for the total outer mass as throughout this survey. For a
stationary choice its discounted value is

\[
V_p(t)=-F_p(t)/(1-\gamma+\gamma t).
\]

This follows by summing the geometric series with return probability
\(1-t\). The Bellman equation is a contraction because the coefficient
of the continuation value lies between zero and \(\gamma<1\). For KL and
an infeasible prior the minimum immediate cost is positive, so the
optimal value \(V_p<0\). At the static projection the score is zero,
while the required contrast is \(-\gamma V_p>0\). A valid KL model is
rejected by this static test.

The stronger result of \cite[Proposition 6]{20} concerns all finite
convex generators. We give a proof because an argument based solely on
the sign of the KL score would leave open whether a nonlinear cost
compensates for the feedback.

\textbf{Theorem 12.1 (\cite{20}, Proposition 6).} In the zero-reward
recurrent experiment on symmetric sites at the middle target, assume a
finite convex normalized generator. Then with \(0<\gamma<1\), optimality
of the ordinary KL projection at every negative-mean prior forces an
affine generator. Conversely an affine generator makes every feasible
law optimal for all priors.

\textbf{Proof.} At the proposed optimum tilt the anchor by \(-\theta\),
\(\theta>0\), and put \(C=\cosh\theta-1\), \(z=\log(1+tC)\),
\(b_0=\gamma/(1-\gamma)\). The required score is

\[
K=\frac{b_0 F_p(t)}{1+b_0t}.
\]

At fixed \(t\) this tends to zero as \(\theta\downarrow0\). The three
arguments \(z-\theta,z,z+\theta\) approach zero from the left, right,
right respectively. The interval in (1) collapses to minus half the jump
at one. Thus there is no jump. Normalize \(f'(1)=0\) so \(f\ge0\). At
fixed \(\theta\) send \(t\downarrow0\). The outer ratios stay bounded
and their weights vanish, so \(K\to0\). All arguments approach their
limits from above. Consequently the normalized right derivative \(h\) is
odd. Oddness and right continuity imply continuity on both sides, so
\(f\) is differentiable.

Write \(B(x)=e^{-x}f(e^x)\), \(A_\theta(z)=(B(z+\theta)+B(z-\theta))/2\)
and \(A(\theta)=A_\theta(0)\). Then \(B'=h-B\) and \(B(0)=B'(0)=0\). For
\(0<z<\log\cosh\theta\),

\[
\begin{aligned}
F_p(t)&=(1-t)B(z)+t A_\theta(z),\qquad t=(e^z-1)/C,\\
\frac{h(\theta+z)-h(\theta-z)}2&=h(z)+K.
\end{aligned}\tag{20}
\]

On each compact interval \([u,v]\subset(0,\infty)\),
\(K/z\to b_0 A(\theta)/C\) uniformly since \(C\) is bounded away from
zero and \(B(z)=o(z)\). Divide the second line of (20) by \(z\) and
integrate in \(\theta\) from \(u\) to \(v\). Cancellation of overlapping
intervals on the left gives limit \(h(v)-h(u)\). Hence
\(L_0=\lim_{z\downarrow0}h(z)/z\) exists, and applying the same identity
to arbitrary intervals yields

\[
h'(\theta)=L_0+b_0 A(\theta)/C .
\]

The right side is continuously differentiable for \(\theta>0\),
justifying the next symmetric expansion without assuming initial
smoothness. We have \(B(z)=L_0 z^2/2+o(z^2)\) by integration, and
\(\partial_z A_\theta(0)=-A(\theta)\) by oddness. Expanding the first
identity in (20) gives

\[
F_p(t)=\frac{A(\theta)}C z+
\left(\frac{L_0}2-\frac{A(\theta)}{2C}\right)z^2+o(z^2).
\]

Since the symmetric difference in (20) is \(zh'(\theta)+o(z^2)\),
expansion of the denominator of \(K\) gives

\[
\lim_{z\downarrow0}\frac{h(z)-L_0z}{z^2}
=-\frac{b_0L_0}2+\frac{b_0 A(\theta)}C\left(\frac12+\frac{b_0}C\right).
\]

The left side is independent of \(\theta\). Thus
\(A(\theta)=k C^2/(C+2b_0)\) for some \(k\ge0\). This is \(O(\theta^4)\)
at zero, whereas oddness gives the two-sided expansion
\(A(\theta)=L_0\theta^2/2+o(\theta^2)\). Hence \(L_0=0\). Now
\(h'(\theta)=O(\theta^2)\) so \(h(z)=O(z^3)\) near zero. The last limit
is both zero and \(b_0 k/2\), forcing \(k=0\). Nonnegativity of \(B\)
makes \(A=0\) imply \(B=0\) everywhere. Restoring the affine part proves
necessity. The converse follows from zero divergence. \(\square\)

\subsubsection{12.3 Recovering a reward after
calibration}\label{recovering-a-reward-after-calibration}

We now leave the mean-constrained state. Suppose ordinary policies on a
finite state-action space are observed in environments \(e=1,\ldots,E\).
Each has discount \(0<\gamma_e<1\), known transitions \(P_e\), positive
reference policy \(p_e\) and known positive observed policy \(\pi_e\).
Assume unconstrained actions at each state, a common reward \(r_0\) and
a common calibrated KL coefficient \(\tau>0\). The scaled reward is
\(w=r_0/\tau\). Define vectors indexed by admissible state-action pairs
and maps from state values by

\[
l_e(x,a)=\log\frac{\pi_e(a\mid x)}{p_e(a\mid x)},\qquad
(B_e u)(x,a)=u(x)-\gamma_e\sum_yP_e(y\mid x,a)u(y).
\]

\textbf{Theorem 12.2 (compatibility, \cite{20}, Theorem 2, following
\cite{CCS,Ro}).} The compatible scaled rewards are exactly

\[
\bigcap_e(l_e+\operatorname{im} B_e).
\]

Let \(\Pi_e\) project orthogonally onto
\((\operatorname{im}B_e)^\perp\). Stack the maps \(\Pi_e\) vertically
into \(\mathcal A\) and the vectors \(\Pi_e l_e\) into \(b\).
Compatibility means \(\mathcal A w=b\). Conditional on consistency,
uniqueness up to a constant is equivalent to
\(\ker\mathcal A=\operatorname{span}\{\mathbf1\}\).

\textbf{Proof.} For action scores \(Q_a\) and reference \(p\),
maximizing \(\sum\pi_a Q_a-D_{\rm KL}(\pi\Vert p)\) gives
\(\log\sum p_a e^{Q_a}\) by subtracting the KL divergence to the
normalized exponential weights. The optimizer is exactly those weights.
Apply this statewise to \(Q=w+\gamma_e P_e u_e\), with \(u_e\) the
scaled value. The log-normalizer is \(u_e(x)\), so \(w=l_e+B_eu_e\).
Conversely if this identity holds, summing the observed probabilities
gives the Bellman equation and recovers the same policy. Uniqueness of
the value follows by contraction of the log-sum-exp Bellman map in the
sup norm, since changing all its inputs by at most \(s\) changes the
log-sum by at most \(s\). Projection eliminates the values. Constants
belong to each image because \(B_e\mathbf1=(1-\gamma_e)\mathbf1\).
Taking differences of solutions gives the kernel criterion. \(\square\)

Consistency is a separate requirement. For example, two identical
environments and references with different observed policies cannot
arise from a common reward, by uniqueness of the maximizing policy. More
generally \(\lVert (I-\mathcal A\mathcal A^\dagger)b\rVert_2\) is the
least possible residual, where the dagger denotes the Moore--Penrose
inverse. Rank alone cannot detect an inconsistent right side.

\subsubsection{12.4 Conditioning with a cycle and a
reset}\label{conditioning-with-a-cycle-and-a-reset}

Following \cite[Corollary 4]{20}, if the kernel criterion holds, restrict
to centered rewards. For \(\sigma\) the smallest singular value of
\(\mathcal A\) on \(\mathbf1^\perp\), centered least squares under
perturbed log records gives

\[
\lVert \widehat w-w\rVert_2\le
\sigma^{-1}\left(\sum_e\lVert \widehat l_e-l_e\rVert_2^2\right)^{1/2}.
\]

This follows from the norm of the restricted pseudoinverse and
contraction of each projector. A uniform policy error
\(\epsilon<\pi_{\min}\) gives a per-entry log error at most
\(\epsilon/(\pi_{\min}-\epsilon)\). This step needs a probability floor
even when the rank calculation is exact.

For an explicit comparison from \cite[Proposition 5]{20}, take two
actions and \(n\ge2\) states. In environment one the transitions are
action-independent, so the image consists of all \((u,u)\), by
invertibility of \(I-\gamma_1P_1\). In environment two one action stays
and the other follows \(T\). Write \(g=\gamma_2\) and \(D=1-g\). The
second image consists of \((Du,(I-gT)u)\). Their intersection
corresponds to \(Tu=u\), a special case of \cite[Proposition 3]{20}. Both
a single directed cycle and uniform reset have only constant fixed
vectors.

In a unitary eigenbasis of either normal matrix \(T\), the two image
lines for eigenvalue \(\eta\) are generated by \((1,1)\) and
\((D,1-g\eta)\). Their absolute normalized inner product is

\[
C_\eta=\frac{|D+1-g\eta|}{\sqrt{2(D^2+|1-g\eta|^2)}} .
\]

The sum of the two complementary projectors has eigenvalues
\(1\pm C_\eta\), by its trace two and determinant \(1-C_\eta^2\). The
constant state mode contributes only the eigenvalue two after centering.
For reset all other eigenvalues of \(T\) are zero, so

\[
\sigma_{\rm reset}^2=1-\frac{D+1}{\sqrt{2(D^2+1)}} .
\]

For a cycle \(\eta=e^{2\pi i k/n}\) and \(1-C_\eta^2=g^2 z/(D^2+2gz)\)
with \(z=\sin^2(\pi k/n)\). This increases with \(z\). Putting
\(z_n=\sin^2(\pi/n)\) gives

\[
\sigma_{\rm cycle}^2=1-\sqrt{1-\frac{g^2 z_n}{D^2+2gz_n}},\qquad
\sigma_{\rm cycle}\sim\frac{\pi g}{\sqrt2 D n}.
\]

At fixed discount, the two designs have identical identification status
but the cycle increasingly amplifies aggregate errors. At small \(n\)
the ordering can reverse. Comparing \(1-C_\eta^2\) gives the cycle a
larger \(\sigma\) exactly for \(2z_n(1+D)>D\). Uniformly bounded
amplification for reset refers to a fixed Euclidean input budget. With a
fixed per-entry error the input budget itself grows like \(\sqrt n\).

\subsection{13. Synthesis and further
experiments}\label{synthesis-and-further-experiments}

\subsubsection{13.1 Which parts of the argument are
shared?}\label{which-parts-of-the-argument-are-shared}

The same elementary condition (1) appears in four roles. A common shift
avoids the corners in exact identification. A fixed negative argument
cancels an uncontrolled term in stability. A periodic translation
preserves a whole interval of possible derivatives in the single-step
proof. In recurrent control the right side of the equation contains the
unknown cost itself. Replacing all four uses by a differentiable
first-order equation would obscure both the hinge and the feedback
obstruction.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.28}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.18}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.54}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Source
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Sections
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Extent of overlap and boundary
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\cite{14}, Thms. 1, 5, 8--9, Lemmas 2, 7, Cor. 3, Props. 4, 6 & §§4, 8--9
& The fixed-slice characterization and logarithmic threshold are source
results. The smooth proof illustrates a smaller case. Section 9.3 adds
the two-sided dichotomy. \\
\cite{16}, Lemma A, Thms. 1, 3, Cor. 2 & §5 & Same unknown-contrast
classification. The bonus calculation measures a scale after shape
restrictions. \\
\cite{17}, Thms. 1--3, Lemma 2.1, Prop. 4 & §§4.3, 6--7 & The tail
extension and common displacement are its proof mechanisms. The
partition argument transfers only mass observations. \\
\cite{18}, Thm. 3, Props. 4--5, 7, Thms. 7.1, 8 & §§8, 11 & Uniform and
exact cutoff results are restated. Exact secant interpolation and
interval feasibility answer a different finite-data question from
normalized spline estimation. \\
\cite{19}, Thm. 3, Cor. 3.1, Prop. 4 & §10 & The moving-anchor argument
and the drifting residual are part of this characterization. Bounded
slopes suffice for the regular-variation argument. \\
\cite{20}, Thms. 1--2, Cor. 4, Props. 3, 5--6 & §12 & Calibration uses
\cite{16}. Compatibility re-expresses earlier inverse-control equations.
The recurrence and conditioning examples are attributed to \cite{20}. \\
\cite{S} & §§1--2 & The overview supplies the research context and
numbering. The proofs here do not rely on the overview. \\
\end{longtable}

The table identifies mathematical overlap, including dependencies among
the six papers. For example, dense anchored tests are an application of
\cite{14}, whereas the non-dense case in \cite{17} needs new information
about translations. Applying \cite{16} to a state with a constant
effective contrast is valid without a dynamic identification theorem.
The work in a control application is to establish constancy and to state
what the subsequent observations can determine.

\subsubsection{13.2 Limits of the
evidence}\label{limits-of-the-evidence}

A search for related characterizations must include both orientations of
relative entropy, inference axioms, moment matching, sufficiency,
coherent updating, and inverse optimization. The comparisons in §2
distinguish these by the admissible objective class, the variable
argument, the family of interventions and the observable conclusion. The
control-cost axioms and proposition numbering are taken from the
accessible working paper \cite{MW00}. The nearest reconstruction and
reformulation comparisons \cite{BLG,TVV} use their public summaries
together with the more detailed accounts in \cite[§1]{14} and \cite[§§1, 4.6]{17}. They are contextual comparisons. No theorem here depends on the
validity of those preprints. The six principal texts used for the
theorem numbering were the author's second-version TeX manuscripts. The
account is selective and does not establish bibliographic priority or
absence of all other equivalent formulations.

In particular, a second proof of an attributed result is not counted as
a new theorem. The three-state calculation in §2.3, the bonus error
ratios in §5.3, the envelopes and interval test in §§11.3--11.5, and the
span bound in §12.1 are derived here for exposition, without claims of
priority. The noisy interval argument uses a specified error model, and
it should not be read as a reanalysis of the numerical experiments in
\cite{18} or \cite{19}.

\subsubsection{13.3 Three design
questions}\label{three-design-questions}

\textbf{Placement in ratio space.} On a compact log interval of length
\(B\) with \(N\) distinct known knots including both endpoints, some gap
is at least \(B/(N-1)\). Conditional on midpoint slopes throughout, §11
gives a worst pointwise error of at least \((H-\mu)B/[4(N-1)]\). Equally
spaced knots attain the corresponding maximum conditional radius by
(19). This ideal calculation leaves a constrained design problem. Each
prior produces a triple linked by (2), its locations depend on the
unknown response, and its knot heights are usually unobserved. Which
implementable priors minimize the maximum projected interval width after
calibration?

\textbf{Uncertain mean.} If \(m\) is replaced by \(m+\Delta m\) with the
same site orientation and \(t\) fixed, the masses move by
\((0,-\Delta m/b,\Delta m/b)\). On a region where both affected masses
remain at least \(p_{\min}>0\) along the change, the absolute change of
the candidate score is at most \(H(1+\rho)|\Delta m|/(bp_{\min})\) by
the mean value theorem. Such a bound loses uniformity precisely where
endpoint tests are informative. A useful next question is whether
jointly observing the middle mass and a noisy mean yields a comparable
identified set without a fixed mass floor.

\textbf{Attainable continuation changes.} The annihilator in §12.1 can
be large when a controller reaches only a restricted family of values.
In a finite model it suffices to test a spanning set of attainable
differences if one is known. Designing interventions that reveal this
span without already knowing the reward is an additional inverse
problem. It precedes use of the scale formula and is distinct from the
rank of \(\mathcal A\).

\subsubsection{13.4 Conclusion}\label{conclusion}

The three-site experiment succeeds because varying the reference moves
the log ratios through overlapping intervals. In the exact problem
overlap identifies a common affine score, with one possible jump when
the reward is unknown. In the approximate problem the size and location
of missing intervals determine what kind of error can be bounded. A
global step works because it compares the same optimizer at infeasible
inputs across many scales. A local test far along the orbit leaves room
for a slowly drifting score. In a controlled experiment one must
additionally determine whether the same reward contrast is being
compared at all. Together these distinctions specify what an observed
choice can justify about an information cost.

\subsection{AI assistance}\label{ai-assistance}

ChatGPT (GPT-6.3 Astra), including the use of Codex, was used to
investigate prior work, rederive and check arguments, develop examples,
draft and revise this survey, and prepare and check the LaTeX source
and PDF. Anthropic Claude
Opus 5.6 and Google Gemini 3.1 Pro supplied AI reviews of three
successive drafts and checked the formatting of three later drafts. The
revision draws on their comments, including the comparison with the
normalized least-squares bound in \cite{18}, the clarification of the
half-line estimate in §8, the comparison with inertial updating, the
hypotheses of the spline estimate, and the orientation of KL in the
comparison table. The uniform-prior example in §2.3 was suggested by
Claude Opus 5.6. The proof checks are AI-assisted mathematical
derivations. They do not constitute independent human peer review or
formal verification.


\begin{thebibliography}{MW00}
\setlength{\itemsep}{2pt}
\let\standarditem\bibitem
\renewcommand{\bibitem}[1]{\standarditem[#1]{#1}}
\setlength{\parsep}{0pt}
\bibitem{14}
E. Kato,
  \href{https://hexagonmath.org/2612.10586}{Characterizing relative
  entropy by one fixed three-point moment constraint}, Hexagon
  2612.10586 (2026).
\bibitem{16}
E. Kato,
  \href{https://hexagonmath.org/2612.10978}{Identifying rewards and
  information costs from constrained choice}, Hexagon 2612.10978
  (2026).
\bibitem{17}
E. Kato,
  \href{https://hexagonmath.org/2612.11098}{Characterizing relative
  entropy by invariance under likelihood tilts}, Hexagon 2612.11098
  (2026).
\bibitem{18}
E. Kato,
  \href{https://hexagonmath.org/2612.11147}{Stability of KL choice and
  finite-design estimation of information costs under a three-point mean
  constraint}, Hexagon 2612.11147 (2026).
\bibitem{19}
E. Kato,
  \href{https://hexagonmath.org/2612.11284}{Likelihood-tilt
  sensitivity of moment-constrained divergence projections on three
  points}, Hexagon 2612.11284 (2026).
\bibitem{20}
E. Kato, \href{https://hexagonmath.org/2612.11320}{From a
  three-action calibration to reward recovery in regularized control},
  Hexagon 2612.11320 (2026).
\bibitem{S}
E. Kato, \href{https://hexagonmath.org/2701.00948}{Recovering
  Mathematical Structure from Partial Information: Relative quantities,
  iteration, rigidity, and statistical identification}, Hexagon
  2701.00948 (2027).
\bibitem{BDP}
A. W. Bloedel, T. Denti and L. Pomatto,
  \href{https://arxiv.org/abs/2510.03482v2}{Modeling information
  acquisition: divergences, duality, and discrete choice},
  \mbox{arXiv:2510.03482v2} (2026).
\bibitem{BF}
J. C. Baez and T. Fritz,
  \href{https://www.tac.mta.ca/tac/volumes/29/16/29-16abs.html}{A
  Bayesian characterization of relative entropy}, Theory and
  Applications of Categories 29 (2014), no.~16, 421--456.
\bibitem{BGP}
D. Bertsimas, V. Gupta and I. Ch.~Paschalidis,
  \href{https://doi.org/10.1007/s10107-014-0819-4}{Data-driven
  estimation in equilibrium using inverse optimization}, Mathematical
  Programming 153 (2015), 595--633.
  \href{https://arxiv.org/abs/1308.3397}{Preprint}.
\bibitem{BGT}
N. H. Bingham, C. M. Goldie and J. L. Teugels,
  \href{https://doi.org/10.1017/CBO9780511721434}{Regular Variation},
  Encyclopedia of Mathematics and its Applications 27, Cambridge
  University Press (1987).
\bibitem{BLG}
J. Bec, T. Le Corre and A. Garivier,
  \href{https://arxiv.org/abs/2610.21872v1}{On minimum divergence for
  distribution reconstruction}, \mbox{arXiv:2610.21872v1} (2026).
\bibitem{BW}
P. G. Bissiri and S. G. Walker,
  \href{https://doi.org/10.1007/s10463-012-0350-4}{Converting
  information into probability measures with the Kullback--Leibler
  divergence}, Annals of the Institute of Statistical Mathematics 64
  (2012), 1139--1160.
\bibitem{C08}
I. Csiszár,
  \href{https://doi.org/10.3390/e10030261}{Axiomatic characterizations
  of information measures}, Entropy 10 (2008), 261--273.
\bibitem{C67}
I. Csiszár,
  \href{https://ndlsearch.ndl.go.jp/books/R100000136-I1572824501190134016}{Information-type
  measures of difference of probability distributions and indirect
  observations}, Studia Scientiarum Mathematicarum Hungarica 2 (1967),
  299--318.
\bibitem{C75}
I. Csiszár,
  \href{https://doi.org/10.1214/aop/1176996454}{I-divergence geometry of
  probability distributions and minimization problems}, Annals of
  Probability 3 (1975), 146--158.
\bibitem{CCS}
H. Cao, S. N. Cohen and L. Szpruch,
  \href{https://arxiv.org/abs/2106.03498}{Identifiability in inverse
  reinforcement learning}, Advances in Neural Information Processing
  Systems 34 (2021), 12362--12373.
\bibitem{CD}
A. Caplin and M. Dean,
  \href{https://doi.org/10.1257/aer.20140117}{Revealed preference,
  rational inattention, and costly information acquisition}, American
  Economic Review 105 (2015), 2183--2203.
\bibitem{CDL}
A. Caplin, M. Dean and J. Leahy,
  \href{https://doi.org/10.1086/719276}{Rationally inattentive behavior:
  Characterizing and generalizing Shannon entropy}, Journal of Political
  Economy 130 (2022), no.~6, 1676--1715.
\bibitem{Cs}
I. Csiszár, \href{https://doi.org/10.1214/aos/1176348385}{Why
  least squares and maximum entropy? An axiomatic approach to inference
  for linear inverse problems}, Annals of Statistics 19 (1991), no.~4,
  2032--2066.
\bibitem{DKT}
A. Dominiak, M. Kovach and G. Tserenjigmid,
  \href{https://arxiv.org/abs/2502.00958v2}{Inertial updating with
  general information}, \mbox{arXiv:2502.00958v2} (2026).
\bibitem{FIS}
D. Fudenberg, R. Iijima and T. Strzalecki,
  \href{https://doi.org/10.3982/ECTA12660}{Stochastic choice and
  revealed perturbed utility}, Econometrica 83 (2015), 2371--2409.
\bibitem{GSP}
M. Geist, B. Scherrer and O. Pietquin,
  \href{https://proceedings.mlr.press/v97/geist19a.html}{A theory of
  regularized Markov decision processes}, ICML, PMLR 97 (2019),
  2160--2169.
\bibitem{Hob}
A. Hobson, \href{https://doi.org/10.1007/BF01106578}{A new
  theorem of information theory}, Journal of Statistical Physics 1
  (1969), 383--391.
\bibitem{Hoe}
W. Hoeffding,
  \href{https://doi.org/10.1080/01621459.1963.10500830}{Probability
  inequalities for sums of bounded random variables}, Journal of the
  American Statistical Association 58 (1963), 13--30.
\bibitem{J}
J. Jiao, T. A. Courtade, A. No, K. Venkat and T. Weissman,
  \href{https://doi.org/10.1109/TIT.2014.2360184}{Information measures:
  the curious case of the binary alphabet}, IEEE Transactions on
  Information Theory 60 (2014), 7616--7626.
\bibitem{JK19}
P. Jizba and J. Korbel,
  \href{https://doi.org/10.1103/PhysRevLett.122.120601}{Maximum entropy
  principle in statistical inference: Case for non-Shannonian
  entropies}, Physical Review Letters 122 (2019), 120601.
\bibitem{JK26}
P. Jizba and J. Korbel,
  \href{https://arxiv.org/abs/2612.12117v2}{System independence and
  non-product models in maximum-entropy inference}, \mbox{arXiv:2612.12117v2}
  (2026).
\bibitem{JMS}
S.-M. Jung, M. S. Moslehian and P. K. Sahoo,
  \href{https://files.ele-math.com/articles/jmi-04-18.pdf}{Stability of
  a generalized Jensen equation on restricted domains}, Journal of
  Mathematical Inequalities 4 (2010), 191--206.
\bibitem{JS}
R. W. Johnson and J. E. Shore,
  \href{https://doi.org/10.1109/TIT.1983.1056747}{Comments on and
  correction to ``Axiomatic derivation of the principle of maximum
  entropy and the principle of minimum cross-entropy''}, IEEE
  Transactions on Information Theory 29 (1983), 942--943.
\bibitem{Kim}
K. Kim, S. Garg, K. Shiragur and S. Ermon,
  \href{https://proceedings.mlr.press/v139/kim21c.html}{Reward
  identification in inverse reinforcement learning}, ICML, PMLR 139
  (2021), 5496--5505.
\bibitem{KL}
S. Kullback and R. A. Leibler,
  \href{https://doi.org/10.1214/aoms/1177729694}{On information and
  sufficiency}, Annals of Mathematical Statistics 22 (1951), 79--86.
\bibitem{KWB}
A. Keshavarz, Y. Wang and S. Boyd,
  \href{https://doi.org/10.1109/ISIC.2011.6045410}{Imputing a convex
  objective function}, IEEE International Symposium on Intelligent
  Control (2011), 613--619.
\bibitem{Le}
T. Leinster, \href{https://arxiv.org/abs/1712.04903}{A short
  characterization of relative entropy}, \mbox{arXiv:1712.04903} (2017).
\bibitem{LYL}
X. Lin, Y. Yin and T. Liu,
  \href{https://arxiv.org/abs/2602.21376v3}{Fenchel-Young estimators of
  perturbed utility models}, \mbox{arXiv:2602.21376v3} (2026).
\bibitem{MW}
L.-G. Mattsson and J. W. Weibull,
  \href{https://doi.org/10.1016/S0899-8256(02)00014-3}{Probabilistic
  choice and procedurally bounded rationality}, Games and Economic
  Behavior 41 (2002), 61--78.
\bibitem{MW00}
L.-G. Mattsson and J. W. Weibull,
  \href{https://swopec.hhs.se/iuiwop/papers/iuiwop0544.pdf}{Probabilistic
  choice as a result of mistakes}, IUI Working Paper 544 (2000).
\bibitem{NHR}
A. Y. Ng, D. Harada and S. Russell,
  \href{https://wordpress.andrewng.org/index.php/publication/policy-invariance-under-reward-transformations-theory-and-application-to-reward-shaping/}{Policy
  invariance under reward transformations: Theory and application to
  reward shaping}, ICML (1999), 278--287.
\bibitem{RB}
F. Radó and J. A. Baker,
  \href{https://doi.org/10.1007/BF02311311}{Pexider's equation and
  aggregation of allocations}, Aequationes Mathematicae 32 (1987),
  227--239.
\bibitem{Ro}
P. Rolland, L. Viano, N. Schürhoff, B. Nikolov and V. Cevher,
  \href{https://proceedings.neurips.cc/paper_files/paper/2022/hash/03bdba50e3741ac5e3eaa0e55423587e-Abstract-Conference.html}{Identifiability
  and generalizability from multiple experts in inverse reinforcement
  learning}, Advances in Neural Information Processing Systems 35
  (2022), 550--564.
\bibitem{SJ}
J. E. Shore and R. W. Johnson,
  \href{https://doi.org/10.1109/TIT.1980.1056144}{Axiomatic derivation
  of the principle of maximum entropy and the principle of minimum
  cross-entropy}, IEEE Transactions on Information Theory 26 (1980),
  26--37.
\bibitem{SK}
A. Schlaginhaufen and M. Kamgarpour,
  \href{https://proceedings.mlr.press/v202/schlaginhaufen23a.html}{Identifiability
  and generalizability in constrained inverse reinforcement learning},
  ICML, PMLR 202 (2023), 30224--30251.
\bibitem{St}
T. Strzalecki,
  \href{https://doi.org/10.3982/ECTA8155}{Axiomatic foundations of
  multiplier preferences}, Econometrica 79 (2011), 47--73.
\bibitem{THG}
A. B. Taylor, J. M. Hendrickx and F. Glineur,
  \href{https://doi.org/10.1007/s10107-016-1009-3}{Smooth strongly
  convex interpolation and exact worst-case performance of first-order
  methods}, Mathematical Programming 161 (2017), 307--345.
\bibitem{TVV}
R. Trésor, T. van de Laar and B. de Vries,
  \href{https://arxiv.org/abs/2606.21551v1}{Reformulation invariance and
  the axiomatic foundations of inference}, \mbox{arXiv:2606.21551v1} (2026).
\bibitem{Uf}
J. Uffink,
  \href{https://doi.org/10.1016/1355-2198(95)00015-1}{Can the maximum
  entropy principle be explained as a consistency requirement?}, Studies
  in History and Philosophy of Modern Physics 26 (1995), 223--261.
\bibitem{V}
J. Vecer, \href{https://arxiv.org/abs/2609.08605v1}{Numeraire
  invariance of entropy-projected martingale measures},
  \mbox{arXiv:2609.08605v1} (2026).
\bibitem{Zh}
C. Zhao,
  \href{https://doi.org/10.3982/TE4535}{Pseudo-Bayesian updating},
  Theoretical Economics 17 (2022), 253--289.
\end{thebibliography}
\end{document}